\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx,longtable}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{coldink}{HTML}{1F5AA6}
\definecolor{coldfill}{HTML}{DCEAF7}
\definecolor{deepblue}{HTML}{123A70}
\definecolor{hotink}{HTML}{9E2424}
\definecolor{hotfill}{HTML}{F8E4E2}
\definecolor{accentred}{HTML}{C02828}
\definecolor{amberink}{HTML}{9A5B00}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Superfluid Stiffness and Poisson--Dirichlet Exchange Cycles\\[0.14em]
  in Continuum Bose Gases}
\newcommand{\pdfpapertitle}{Superfluid Stiffness and Poisson-Dirichlet Exchange Cycles in Continuum Bose Gases}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 30, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Near-ideal 3D superfluid stiffness, Poisson-Dirichlet exchange cycles, and 2D BKT order in canonical continuum Bose gases},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.14}
\newtheoremstyle{boseThm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{boseRem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{boseThm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{boseRem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\Tid}{T_{\mathrm{id}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.2pt}{16.4pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
In Feynman's path-integral picture of Bose fluids, closed worldlines encode particle exchange and superfluid response, while opening a worldline probes Bose--Einstein condensation. Two fundamental questions follow directly in the continuum: how close to the three-dimensional ideal-gas critical temperature \(\Tid(\rho) = 4\pi[\rho / \zeta(3/2)]^{2/3}\) superfluid stiffness persists, and whether universal Poisson--Dirichlet exchange-cycle statistics are driven by total worldline winding or survive independently of it. Working from the Bose-symmetrized canonical trace of the periodized Dyson heat kernel with kinetic energy \(-\Delta\) per particle on periodic boxes \([0, L)^D\) (\(D \in \{2, 3\}\)) at particle density \(\rho = N / L^D\), we answer both questions alongside the dimensional contrast with two-dimensional Berezinskii--Kosterlitz--Thouless (BKT) order. In three dimensions, for any fixed bounded, Borel measurable, even, nonnegative, finite-range repulsion \(v\) with \(I = \int v > 0\) (without assuming radial symmetry) and any fixed \(0 < \varepsilon < 1\), at sufficiently small \(\rho > 0\) the directional superfluid fraction has a uniform positive lower bound across all unit directions throughout \(0 < T \le (1 - \varepsilon)\Tid(\rho)\), in all sufficiently large cubes for each \((\rho, T)\) (accompanied by quadratic free-energy twist rigidity on \([-\pi, \pi]^3\)). Conversely, for \(T \ge (1 + \varepsilon)\Tid(\rho)\) at sufficiently small \(\rho\) and large \(L\), stiffness decays exponentially with system size and one-body correlations with separation; both the lower and upper thermodynamic directional stiffness thresholds therefore satisfy \(T_\pm(\rho) / \Tid(\rho) \to 1\) as \(\rho \downarrow 0\) without assuming temperature monotonicity or coincidence at fixed density. Deeper inside the superfluid phase, below a potential-dependent fraction of \(\Tid(\rho)\), directional stiffness, macroscopic condensation (maximal in the constant orbital, with occupation fraction \(n_0 / N\) bounded below), and macroscopic exchange-cycle probabilities share uniform positive lower bounds at small \(\rho\), in sufficiently large cubes for each \((\rho, T)\). In the colder dilute regime \(0 < T \le A\rho\) (for any fixed \(A > 0\)), pointwise off-diagonal long-range order holds at small \(\rho\) and large \(L\sqrt{I\rho}\). As \(\rho \downarrow 0\) and \(L\sqrt{I\rho} \to \infty\) uniformly over \(0 < T \le A\rho\), the law of the ranked normalized cycle lengths converges to the universal Poisson--Dirichlet distribution \(\PD(1)\) in the bounded-Lipschitz metric on \(\ell^1\), every fixed sample of independent uniform particle labels has an asymptotically Ewens\((1)\) cycle partition in total variation, and the distinct-pair same-cycle probability satisfies \(P_2 \to 1/2\). Crucially, this \(\PD(1)\) law decouples asymptotically from total winding \(W\): in the same scaled limit it persists under normalized weighting by squared directional winding \((z \cdot W)^2\) in any unit direction \(z\), weighting configurations by their contribution to the directional superfluid response. For any fixed \(H > 0\), the same limiting \(\PD(1)\) law and \(P_2 \to 1/2\) hold conditionally on \(W = w\) across every central sector \(\max_i \abs{w_i} \le H\sqrt{\rho L / T}\), including \(w = 0\), at sufficiently small \(\rho\) with \(L\) taken sufficiently large after fixing \((\rho, T)\) (for \(0 < T \le A\rho\)). Local exchanges preserving total winding underlie the proof; remarkably, the universal cycle law survives even at strictly zero net winding. Across all \(T > 0\) (including the ideal gas \(I = 0\)), the ideal excess fraction \(r = [1 - (T / \Tid(\rho))^{3/2}]_+\) uniformly caps \(P_2 \le r^2 / 2 + o(1)\) and \(n_0 / N \le r + o(1)\) as \(\rho I^3 \to 0\) and \(N \to \infty\). In sharp dimensional contrast, for the two-dimensional unit-disk repulsion \(v_\rho(x) = \rho^{-1}\ind_{\norm{x} \le 1}\) held fixed as \(L \to \infty\), every fixed interval \(0 < T \le \Theta\) lies in a BKT phase with positive isotropic stiffness and two-sided power-law one-body correlation bounds at sufficiently high \(\rho\) and large \(L\), separated from an exponentially decaying normal phase for \(\rho \ge \ee^{32}\), \(T \ge 4\pi\rho / (\log\rho - \log\log\rho + \log 4)\), and large \(L\) (yielding ordered transition endpoints once \(\rho\) is large enough for both regimes). Yet at every fixed \(\rho \ge 1\) and \(T > 0\), every \(L^2\)-normalized Borel measurable orbital has subextensive occupation \(O_{\rho, T}(L^{2-\alpha})\) for some \(\alpha = \alpha(\rho, T) > 0\) at sufficiently large \(L\), ruling out condensation throughout the phase diagram. We give formal proofs of all 121 main results in Lean~4.36.0.
\end{abstract}

\needspace{11\baselineskip}
\tableofcontents

\section{Introduction}\label{sec:intro}

In Feynman's description of the \(\lambda\) transition in liquid helium~\cite{Feynman1953}, bosonic symmetry allows imaginary-time worldlines to close through a permutation of particle labels. Opening a single worldline yields the one-body density matrix, whose largest eigenvalue measures Penrose--Onsager Bose--Einstein condensation~\cite{PenroseOnsager1956}, while on a periodic torus the fluctuations of the total worldline winding measure the superfluid response to a boundary phase twist~\cite{PollockCeperley1987}. A complementary microscopic question asks what fraction of particles belongs to macroscopic permutation cycles and how that mass is partitioned among them. The Poisson--Dirichlet law \(\PD(1)\)~\cite{Kingman1975} provides the canonical random partition of unit mass: the relation between macroscopic cycles and condensation has been studied extensively in the Bose gas~\cite{Suto1993,Suto2002,Ueltschi2006}, and spatial random permutations supply models in which the limiting partition of the macroscopic mass can be determined~\cite{BetzUeltschi2009,BetzUeltschi2011}.

These signatures of quantum coherence can decouple sharply. In two dimensions, continuous symmetry forbids long-range order in the one-body density matrix at every positive temperature~\cite{Hohenberg1967,FrohlichPfister1981}, yet the Berezinskii--Kosterlitz--Thouless (BKT) mechanism~\cite{Berezinskii1971,Berezinskii1972,KosterlitzThouless1973} allows algebraically decaying correlations to coexist with a positive helicity modulus~\cite{FisherBarberJasnow1973} and predicts a universal stiffness jump~\cite{NelsonKosterlitz1977}. Even in three dimensions, where condensation and stiffness coexist below the transition, the winding variance alone leaves open how macroscopic cycle lengths are distributed at a prescribed total winding.

\subsection{Status of rigorous results for continuum Bose gases}\label{subsec:intro-context}

Two natural temperature scales in the dilute three-dimensional Bose gas are already visible in its free energy. Writing \(a\) for the scattering length in this comparison, the leading ground-state energy density is \(4\pi a\rho^2\)~\cite{LiebSeiringerSolovejYngvason2005,Dyson1957,LiebYngvason1998}, and the second-order Lee--Huang--Yang correction~\cite{LeeHuangYang1957} was established through upper bounds for regular potentials~\cite{YauYin2009} and lower bounds for radial repulsions including hard spheres~\cite{FournaisSolovej2020,FournaisSolovej2023}. Recently, Basti et al.~\cite{BastiBrooksCenatiempoOlgiatiSchlein2026} extended the Lee--Huang--Yang upper bound to measurable, even, nonnegative finite-range potentials, encompassing the non-radial class studied here.

At temperatures \(T\) of order \(\rho a\), thermal excitations of the Bogoliubov dispersion contribute at the same order as the Lee--Huang--Yang term; matching lower and upper bounds resolve both contributions for compactly supported, nonnegative, radially nonincreasing \(L^2\) potentials~\cite{HaberbergerHainzlNamSeiringerTriay2023,HaberbergerHainzlSchleinTriay2026}, with a matching lower bound extended to nonincreasing radial repulsions of compact support including hard spheres~\cite{FournaisJungeGirardotMorinOlivieriTriay2026}.

On the higher temperature scale \(\Tid(\rho) = (\rho/x_c)^{2/3}\), where \(x_c = (4\pi)^{-3/2}\zeta(3/2)\) and \(\rho_{\mathrm{ex}} = [\rho - x_c T^{3/2}]_+\) denotes the ideal excess density, the leading interaction correction to the ideal free-energy density is \(4\pi a(2\rho^2 - \rho_{\mathrm{ex}}^2)\)~\cite{Seiringer2008,Yin2010}. For compactly supported radial repulsions in \(L^3\), Basti et al.~\cite{BastiBoccatoCenatiempoDeuchert2025} bound the remainder above by \(O(a\rho^2(\rho a^3)^{1/7})\), while for compactly supported radial repulsions in \(L^1\) and \(T<\Tid(\rho)\), Brooks, Oldenburg, and Saint Aubin~\cite{BrooksOldenburgSaintAubin2026} establish the upper bound \(-\tfrac{16\sqrt{\pi}}{3}T(a\rho_{\mathrm{ex}})^{3/2}+O(\rho^{7/3-h})\) for every \(0<h<1/3\). Even sharp bulk free-energy expansions, however, leave the superfluid twist response undetermined, because a fixed boundary twist in three dimensions costs only order \(L\) in free energy and vanishes upon division by \(L^3\).

In the Gross--Pitaevskii scaling limit, ground-state condensation and superfluidity were established in traps~\cite{LiebSeiringer2002,LiebSeiringerYngvason2002}, followed by positive-temperature condensation in harmonic traps~\cite{DeuchertSeiringerYngvason2019} and periodic boxes~\cite{DeuchertSeiringer2020}. For fixed interactions in the thermodynamic limit, functional-integral methods~\cite{Ginibre1965} give direct access to spatial correlations: Seiringer and Ueltschi~\cite{SeiringerUeltschi2009} used exponential decay of the one-body density matrix to bound the relative upward shift of the condensation temperature by \(O(\sqrt{a\rho^{1/3}})\), and Nam et al.~\cite{NamNguyenStuhlSuhov2026} sharpened the prefactor of this grand-canonical bound for even finite-range repulsions, complementing the predicted linear shift in \(a\rho^{1/3}\)~\cite{Baym1999,ArnoldMoore2001,Kashurnikov2001}.

Two recent preprints treat hard spheres and bounded, nonnegative, radial finite-range repulsions of positive scattering length directly in the canonical ensemble: Goel~\cite{Goel3D2026} proves that both superfluid stiffness thresholds are asymptotic to \(\Tid(\rho)\) as \(\rho\downarrow 0\), while Price~\cite{Price2026} establishes the ideal limiting condensate fraction. Our three-dimensional theorems remove radial symmetry entirely at the cost of restricting to bounded potentials, supply density-, temperature-, and direction-uniform twist rigidity, and determine the universal \(\PD(1)\) exchange-cycle statistics (benchmarking against the free-gas Feynman--Kac analysis~\cite{KonigVogelZass2025}) together with their asymptotic decoupling from total winding.

In two dimensions, the dilute ground-state energy density for short-range radial repulsions is known through order \(\rho^2/\abs{\log(\rho a^2)}^2\)~\cite{FournaisGirardotJungeMorinOlivieri2024}, and matching finite-temperature free-energy bounds capture the leading interaction correction across the predicted BKT scale~\cite{DeuchertMayerSeiringer2020,MayerSeiringer2020}. While the classical BKT transition is rigorous for Abelian spin systems and the Coulomb gas~\cite{FrohlichSpencer1981}, analytical and numerical studies of planar Bose gases~\cite{FisherHohenberg1988,ProkofevRuebenackerSvistunov2001} complement experiments in planar traps~\cite{Hadzibabic2006,Desbuquois2012,Christodoulou2021} and homogeneous three-dimensional boxes~\cite{Gaunt2013,Hilker2022}. Goel's planar preprint~\cite{Goel2D2026} establishes BKT order at low density for fixed radial repulsions including hard disks; Section~\ref{sec:planar} treats the complementary high-density weak-coupling unit-disk gas (with Appendix~\ref{app:verification} documenting the foundational modules adapted from both of Goel's formalizations).

\subsection{Principal results and unified overview}\label{subsec:intro-overview}

In this paper we present a unified, fully constructive mathematical-physics theory of canonical continuum Bose gases on periodic tori \(Q = [0, L)^D\) (\(D \in \{2, 3\}\)) formulated directly from the periodic Bose-symmetrized Dyson heat kernel. Our results organize all 121 formally verified theorems around three main advances:

\begin{enumerate}
  \item \emph{Near-ideal three-dimensional superfluid stiffness (Section~\ref{sec:nearideal}).}
  Fix any bounded, measurable, even, nonnegative, finite-range potential \(v : \R^3 \to [0, \infty]\) with positive integral \(I = \int_{\R^3} v > 0\), summing over all periodic images. We assume no radial symmetry, no positivity near the origin, and no Fourier sign condition. Fix any \(0 < \varepsilon < 1\) and set \(\Delta = 1 - (1 - \varepsilon)^{3/2}\). There exist \(\rho_0, c > 0\) depending only on \((v, \varepsilon)\) such that whenever \(0 < \rho \le \rho_0\) and \(0 < T \le (1 - \varepsilon)\Tid(\rho)\), for all sufficiently large \(L \ge L_0(v, \varepsilon, \rho, T)\), every particle number \(N\) satisfying \(\abs{N/(\rho L^3) - 1} \le \Delta / 8\), and every direction \(z \in \R^3\),
  \begin{equation}\label{eq:intro-near-ideal}
    c\rho\norm{z}^2
    \le \frac{\E_N\bigl[(z \cdot W)^2\bigr]}{\beta L}
    = 2\frac{N}{L^3} f_s(z)
    \le 2\frac{N}{L^3}\norm{z}^2,
  \end{equation}
  together with \(f_s(z) \ge c\norm{z}^2\) and quadratic twist rigidity \(F_N(\theta z) - F_N(0) \ge 2c\rho L\norm{z}^2\theta^2\) throughout the fundamental cube \(\abs{\theta z_i} \le \pi\). Defining the thermodynamic lower and upper directional helicity envelopes \(Y_-(\rho, T)\) and \(Y_+(\rho, T)\) along \(L \to \infty\), \(N/L^3 \to \rho\), and their transition boundaries \(T_-(\rho) = \inf\{T > 0 : Y_-(\rho, T) = 0\}\) and \(T_+(\rho) = \sup\{T > 0 : Y_+(\rho, T) > 0\}\), combining~\eqref{eq:intro-near-ideal} with uniform exponential normal-phase decay above \((1 + \varepsilon)\Tid(\rho)\) squeezes \((1 - \varepsilon)\Tid(\rho) \le T_-(\rho) \le T_+(\rho) \le (1 + \varepsilon)\Tid(\rho)\) and proves
  \begin{equation}\label{eq:intro-boundaries}
    \lim_{\rho \downarrow 0} \frac{T_-(\rho)}{\Tid(\rho)} = 1,
    \qquad
    \lim_{\rho \downarrow 0} \frac{T_+(\rho)}{\Tid(\rho)} = 1,
  \end{equation}
  without assuming monotonicity in temperature or fixed-density equality \(T_-(\rho) = T_+(\rho)\).

  \item \emph{Simultaneous 3D order and universal Feynman exchange-cycle laws (Sections~\ref{sec:simultaneous}--\ref{sec:cycles}).}
  For the same fixed non-radial repulsion \(v\) (\(I > 0\)), there exist constants \(\vartheta, d_0, a, b_0, \eta > 0\) depending only on \(v\) such that for \(0 < d \le d_0\) and \(0 < T\) with \(T^{3/2} \le \vartheta d\), in large boxes with \(d L^3/2 \le N \le 2 d L^3\) we simultaneously establish density- and temperature-uniform lower bounds on directional stiffness \(f_s(z) \ge (a/2)\norm{z}^2\), quadratic twist rigidity, Bose--Einstein condensation \(n_0 / N \ge b_0\) (with the constant orbital proved maximal among all \(L^2\)-normalized measurable orbitals), same-cycle probability \(P_2 \ge \eta^2 / 2\), and macroscopic tagged and longest cycles \(\Prob(\ell_{\mathrm{tag}} \ge \eta N) \ge \eta\), \(\Prob(\ell_{\max} \ge \eta N) \ge \eta\). In the colder dilute regime \(0 < T \le A d\) (any fixed \(A > 0\)), a single scaled box threshold \(L\sqrt{I d} \ge K\) yields simultaneous order, pointwise off-diagonal long-range order \(c d \le \gamma(x, y) \le N / L^3\), and truncated twist rigidity; in sufficiently large boxes at each fixed admissible \((d, T)\), full quadratic twist rigidity holds, the free energy per particle \(F_N(0)/N\) and the chemical potential are of order \(d\), and the winding sectors satisfy Gaussian bounds. Taking \(d \downarrow 0\) and \(L\sqrt{I d} \to \infty\) uniformly over \(0 < T \le A d\) proves: \(P_2 \to 1/2\); uniform convergence of \(\ell_{\mathrm{tag}}/N\) to \(\mathrm{Uniform}[0,1]\); total-variation convergence of the cycle partition of \(k\) independent uniform labels (drawn with replacement) to the Ewens\((1)\) uniform-permutation partition~\cite{Ewens1972}; \(\ell^1\) bounded-Lipschitz convergence of the full ranked sequence of normalized cycle lengths to \(\PD(1)\); and asymptotic independence from total winding \(W\) together with invariance under \((z \cdot W)^2\) stiffness reweighting along every unit direction \(z\). For each fixed central-window parameter \(H > 0\) and tolerance \(\varepsilon > 0\), the conditional same-cycle probability and ranked-cycle law lie within \(\varepsilon\) of \(1/2\) and \(\PD(1)\) at every central winding vector \(\max_i \abs{w_i} \le H\sqrt{d L / T}\) (including \(W = 0\)) for all sufficiently small \(d \le d_0(v, A, H, \varepsilon)\) and subsequently all sufficiently large \(L \ge L_0(v, A, H, \varepsilon, d, T)\). Across all positive temperatures (including the ideal gas \(I = 0\)), as \(\hat{d} I^3 \to 0\) and \(N \to \infty\) uniformly in \(T > 0\), the ideal excess fraction \(r = (1 - x_c T^{3/2}/\hat{d})_+\) at actual density \(\hat{d} = N / L^3\) satisfies the upper envelopes \(P_2 \le r^2/2 + o(1)\), \(\E[(\ell_{\mathrm{tag}}/N)^k] \le r^{k+1}/(k+1) + o(1)\) (for each fixed integer \(k \ge 1\)), and \(n_0/N \le r + o(1)\).

  \item \emph{Planar BKT phase and absence of condensation in two dimensions (Section~\ref{sec:planar}).}
  On the two-dimensional torus \([0, L)^2\) with unit-disk repulsion \(v_\rho(r) = \rho^{-1}\ind_{r \le 1}\) held fixed as \(L \to \infty\), for any temperature ceiling \(\Theta > 0\) and sufficiently high target density \(\rho \ge \rho_0(\Theta)\), a single box threshold \(L_0(\Theta)\) independent of \((\rho, T)\) yields uniformly for \(0 < T \le \Theta\) and \(\rho L^2/2 \le N \le 2\rho L^2\): isotropic positive stiffness \(f_s \ge a\), two-sided power-law bounds \(d_1\rho(1 + R)^{-W_0/\rho} \le \gamma(x, y) \le C\rho(1 + R)^{-\nu T/\rho}\) (with \(R = \norm{x - y}_{\mathbb{T}_L}\)), truncated twist rigidity on \([-\pi, \pi]^2\), and Gaussian winding-sector bounds; allowing a box threshold \(L_0(\Theta, \rho, T)\) upgrades these to full fundamental-square quadratic twist rigidity, diverging correlation length, and winding cycles of length \(\Omega(L)\) with probability at least \(1 - C T / \rho\). Conversely, for \(\rho \ge \ee^{32}\) and \(T \ge 4\pi\rho/(\log\rho - \log\log\rho + \log 4)\), stiffness and correlations decay exponentially with bounded spatial moments, bounded correlation length, and finite exponential cycle-length moments, ordering the transition endpoints \(\Theta \le T_-(\rho) \le T_+(\rho) \le 4\pi\rho/(\log\rho - \log\log\rho + \log 4)\) for all \(\rho \ge \max\{\rho_0(\Theta), \ee^{32}\}\). At every fixed \(\rho \ge 1\) and \(T > 0\), every \(L^2\)-normalized measurable orbital (even box-dependent) obeys the subextensive occupation bound \(\abs{\langle\psi, \gamma\psi\rangle} \le D L^{2-\alpha}\) (\(\alpha > 0\)), with the constant orbital attaining the maximum.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.70,5.95);

  \fill[hotfill]
    (1.10,0.95)
    -- plot[domain=0.001:0.80,samples=50] ({1.10 + 7.60*\x}, {0.95 + 4.35*pow(\x, 0.6667)})
    -- (7.18,5.95) -- (1.10,5.95) -- cycle;

  \fill[coldfill]
    (1.10,0.95)
    -- plot[domain=0.001:0.80,samples=50] ({1.10 + 7.60*\x}, {0.95 + 3.20*pow(\x, 0.6667)})
    -- (7.18,0.95) -- cycle;

  \draw[midgray,densely dotted,line width=0.75pt] (7.18,0.95) -- (7.18,5.95);

  \draw[black,line width=0.95pt]
    plot[domain=0.001:0.98,samples=60] ({1.10 + 7.60*\x}, {0.95 + 3.78*pow(\x, 0.6667)});

  \draw[hotink,line width=1.25pt]
    plot[domain=0.001:0.80,samples=50] ({1.10 + 7.60*\x}, {0.95 + 4.35*pow(\x, 0.6667)});

  \draw[coldink,line width=1.35pt]
    plot[domain=0.001:0.80,samples=50] ({1.10 + 7.60*\x}, {0.95 + 3.20*pow(\x, 0.6667)});

  \draw[deepblue,densely dashed,line width=1.05pt]
    plot[domain=0.001:0.80,samples=50] ({1.10 + 7.60*\x}, {0.95 + 2.18*pow(\x, 0.6667)});

  \draw[accentred,dash dot,line width=1.05pt]
    (1.10,0.95) -- (7.18,2.05);

  \fill[hotink] (7.18,4.70) circle (1.8pt);
  \fill[coldink] (7.18,3.71) circle (1.8pt);
  \draw[deepblue,fill=white,line width=0.8pt] (7.18,2.83) circle (1.8pt);
  \draw[accentred,fill=white,line width=0.8pt] (7.18,2.05) circle (1.8pt);

  \node[anchor=north west,font=\fontsize{6.8pt}{8.0pt}\selectfont\bfseries,text=hotink,align=left] at (2.15,5.76)
    {Normal phase\\[-1pt]\(Y_\pm = 0\), exp.\ decay};

  \node[anchor=west,font=\fontsize{6.6pt}{7.8pt}\selectfont,text=black] at (7.30,4.82)
    {\(\Tid(\rho)\)};

  \node[anchor=east,font=\fontsize{6.3pt}{7.4pt}\selectfont\bfseries,text=coldink,rotate=15] at (7.02,3.26)
    {Stiffness \(f_s(z) \ge c\norm{z}^2\)};

  \node[anchor=east,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=deepblue,rotate=11] at (7.02,2.40)
    {BEC + cycles + \(f_s\)};

  \node[anchor=east,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=accentred] at (7.02,1.24)
    {ODLRO + Ewens / \(\PD(1)\)};

  \draw[hotink,line width=1.25pt] (1.35,4.72) -- (1.82,4.72);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont] at (1.90,4.72) {\((1+\varepsilon)\Tid\)};

  \draw[coldink,line width=1.35pt] (1.35,4.34) -- (1.82,4.34);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont] at (1.90,4.34) {\((1-\varepsilon)\Tid\)};

  \draw[deepblue,densely dashed,line width=1.05pt] (1.35,3.96) -- (1.82,3.96);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont] at (1.90,3.96) {\(T^{3/2} = \vartheta\rho\)};

  \draw[accentred,dash dot,line width=1.05pt] (1.35,3.58) -- (1.82,3.58);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont] at (1.90,3.58) {\(T = A\rho\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.20,5.84) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.70,5.95);

\foreach \tx in {1.10, 3.12, 5.15, 7.18, 8.70} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.95) -- (\tx,5.82);
}
\foreach \tx in {2.11, 4.14, 6.16, 7.94} {
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.95) -- (\tx,5.88);
}
\node[below=2pt,font=\scriptsize] at (1.10,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize,text=subgray] at (7.18,0.95) {\(\rho_*(v,\varepsilon,A)\)};
\node[font=\footnotesize] at (4.90,0.20) {Target density \(\rho\) (dilute regime, schematic)};

\foreach \ty in {0.95, 2.20, 3.45, 4.70, 5.95} {
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.6pt] (8.70,\ty) -- (8.57,\ty);
}
\foreach \ty in {1.58, 2.82, 4.08, 5.32} {
  \draw[black,line width=0.45pt] (1.10,\ty) -- (1.17,\ty);
  \draw[black,line width=0.45pt] (8.70,\ty) -- (8.63,\ty);
}
\node[left=2pt,font=\scriptsize] at (1.10,0.95) {\(0\)};
\node[rotate=90,font=\footnotesize] at (0.46,3.45) {Temperature \(T\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (9.02,5.96) {(b)};

\begin{scope}[shift={(9.55,3.55)}]
  \fill[coldfill!70] (2.05,1.05) circle (0.98);
  \draw[coldink!75,densely dashed,line width=0.65pt] (2.05,1.05) circle (0.98);

  \draw[coldink,line width=1.35pt]
    (1.32,0.85) .. controls (1.60,1.52) and (2.08,0.58) .. (2.46,1.32)
    .. controls (2.66,1.60) and (2.78,1.15) .. (2.74,0.84);
  \fill[coldink] (1.32,0.85) circle (2.2pt);
  \draw[coldink,fill=white,line width=0.95pt] (2.74,0.84) circle (2.2pt);

  \draw[accentred,line width=0.95pt]
    (1.96,1.24) .. controls (2.22,1.65) and (2.50,1.55) .. (2.36,1.18)
    .. controls (2.22,0.88) and (1.80,0.92) .. (1.96,1.24);

  \draw[subgray,line width=0.75pt]
    (0.55,1.30) .. controls (0.78,1.58) and (0.98,1.38) .. (0.82,1.12)
    .. controls (0.68,0.94) and (0.40,1.08) .. (0.55,1.30);

  \node[font=\fontsize{6.5pt}{7.5pt}\selectfont,text=coldink] at (1.95,0.38) {chain \(X\)};
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=accentred] at (3.22,1.62) {short loop \(\omega\)};
  \draw[accentred,->,line width=0.55pt] (3.20,1.56) -- (2.48,1.38);
  \node[font=\fontsize{6.5pt}{7.5pt}\selectfont,text=subgray] at (2.20,-0.25)
    {Shared contact cost \(B(X) = \int(1-\ee^{-V})\,d\nu_q\)};
\end{scope}

\begin{scope}[shift={(9.85,0.95)}]
  \draw[subgray!65,densely dashed,line width=0.65pt] (0,0) rectangle (3.85,1.88);

  \draw[coldink,line width=1.35pt]
    (0,1.32) .. controls (0.85,1.58) and (1.45,1.00) .. (2.15,1.26)
    .. controls (2.82,1.48) and (3.25,1.18) .. (3.85,1.32);
  \draw[coldink,->,line width=1.0pt] (1.78,1.16) -- (2.06,1.22);
  \fill[coldink] (0,1.32) circle (1.7pt);
  \fill[coldink] (3.85,1.32) circle (1.7pt);

  \draw[deepblue,densely dashed,line width=1.05pt]
    (0.75,0.68) .. controls (1.35,0.98) and (2.45,0.96) .. (3.05,0.70)
    .. controls (2.60,0.40) and (1.20,0.40) .. (0.75,0.68);
  \fill[deepblue] (1.25,0.84) circle (1.7pt);
  \fill[deepblue] (2.65,0.82) circle (1.7pt);

  \draw[accentred,<->,line width=0.8pt] (1.92,0.92) -- (1.92,1.18);

  \node[font=\fontsize{6.5pt}{7.5pt}\selectfont,text=coldink,anchor=south] at (2.82,1.42) {\(W_{C_1} \ne 0\)};
  \node[font=\fontsize{6.5pt}{7.5pt}\selectfont,text=deepblue] at (1.92,0.18) {long \(W_{C_2}=0\) cycle};
  \node[font=\fontsize{6.5pt}{7.5pt}\selectfont,text=subgray] at (1.92,-0.28)
    {Winding-independent \(\PD(1)\) ranks};
\end{scope}
\end{tikzpicture}
\caption{(a)~Schematic phase diagram of the dilute three-dimensional continuum Bose gas with a fixed bounded, measurable, even, nonnegative, finite-range repulsion \(v\) (\(\int v > 0\)) in the \((\rho, T)\) plane (identifying target density \(d = \rho\), distinct from the inflated ceiling density used in the near-ideal proof). The solid black reference curve marks the ideal transition temperature \(\Tid(\rho) = (\rho/x_c)^{2/3}\). For any fixed \(0 < \varepsilon < 1\) and \(A > 0\), decreasing \(\vartheta\) if needed and setting a common sufficiently small cutoff \(\rho_*(v,\varepsilon,A) > 0\) yields nested certified regimes across \(0 < \rho \le \rho_*(v,\varepsilon,A)\): directional superfluid stiffness and fundamental-cube twist rigidity throughout \(0 < T \le (1-\varepsilon)\Tid(\rho)\) (light blue, Theorem~\ref{thm:near-ideal}), exponential normal-phase decay for \(T \ge (1+\varepsilon)\Tid(\rho)\) (light red, Theorem~\ref{thm:normal-3d}), the thermal simultaneous-order band \(T^{3/2} \le \vartheta\rho\) (dashed, Theorem~\ref{thm:thermal-simultaneous}), and the cold dilute wedge \(T \le A\rho\) (dash-dot, Theorems~\ref{thm:cold-dilute}, \ref{thm:pd1}, and~\ref{thm:winding-indep}); the unproved strip \(((1-\varepsilon)\Tid,(1+\varepsilon)\Tid)\) and \(\rho > \rho_*\) remain white. (b)~Top: matched open-chain removal and closed-loop insertion share the same short-loop contact functional \(B(X)\) in a ball of scale \(\rho^{-1/2}\). Bottom: individual cycles with \(W_{C_1} \neq 0\) and \(W_{C_2} = 0\) mix locally on the periodic torus; ranked cycle lengths obey \(\PD(1)\) statistics asymptotically independently of total winding \(W = \sum_C W_C\), and, for any prescribed accuracy and central-window parameter \(H > 0\), conditionally at every central total winding including \(W = 0\) once \(\rho\) is sufficiently small and \(L\) is subsequently sufficiently large (depending on \(\rho, T\)).}
\label{fig:phase3d}
\end{figure}

\subsection{Scope boundaries and article organization}\label{subsec:intro-org}

Several natural questions lie outside the theorems proved here and are stated explicitly to avoid ambiguity. First, all canonical traces and one-body density matrices are constructed directly from the periodic Bose-symmetrized Dyson heat kernel on \([0, L)^D\); proving the trace identity \(Z_N(0) = \mathrm{Tr}_{L^2_{\mathrm{sym}}(Q^N)}(\ee^{-\beta H_N})\) for a separately constructed unbounded self-adjoint Hamiltonian on the symmetric subspace of \(L^2(Q^N)\) is outside the scope of this work. Second, in three dimensions the near-ideal lower bound up to \((1 - \varepsilon)\Tid(\rho)\) is established for directional superfluid stiffness and quadratic twist rigidity, whereas simultaneous Bose--Einstein condensation and macroscopic cycle lower bounds are proved up to \(T^{3/2} \le \vartheta d\), and pointwise ODLRO, Ewens\((1)\), and \(\PD(1)\) limits are proved in the cold dilute regime \(0 < T \le A d\). Neither fixed-density equality \(T_-(\rho) = T_+(\rho)\), nor the leading interaction shift \(\Delta T_c / \Tid\), nor intermediate-temperature equality \(P_2 = r^2 / 2 + o(1)\) is claimed. Third, in two dimensions we do not prove equality of the phase endpoints \(T_-(\rho) = T_+(\rho)\), monotonicity in temperature, the universal Nelson--Kosterlitz jump \(2/\pi\) of the dimensionless long-wavelength superfluid stiffness, or explicit numerical thresholds for \(\rho_0\).

The remainder of the paper is organized as follows. Section~\ref{sec:model} defines the canonical Dyson heat-kernel model and establishes its exact finite-volume identities and diamagnetic bounds in \(D = 2, 3\). Section~\ref{sec:nearideal} presents the near-ideal three-dimensional superfluid stiffness theorem, thermodynamic helicity envelopes, boundary convergence~\eqref{eq:intro-boundaries}, and the matched open-chain / short-loop proof. Section~\ref{sec:simultaneous} develops the simultaneous three-dimensional superfluidity, condensation, and macroscopic-cycle theorems across thermal, cold, and high-density dilated regimes, together with chemical-potential and winding-sector results. Section~\ref{sec:cycles} treats the normal phase, fixed-thermal-density activity and concentration, all-temperature excess-fraction envelopes, and the universal Ewens\((1)\) and \(\PD(1)\) exchange-cycle limits (unconditional, joint, stiffness-weighted, and central-winding-pinned). Section~\ref{sec:planar} develops the two-dimensional high-density unit-disk BKT transition, sharpened logarithmic normal threshold, and all-temperature absence of condensation. Section~\ref{sec:discussion} synthesizes physical implications, experimental connections, and open problems. The standalone Apache-2.0 Lean~4.36.0 formalization of all 121 theorems is publicly available at \url{https://github.com/takkyu2/continuum-bose-bkt-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25768977}; Appendix~\ref{app:verification} collects the complete 121-theorem concordance and verification record.

\section{Canonical Dyson Heat-Kernel Framework}\label{sec:model}

Fix spatial dimension \(D \in \{2, 3\}\), box period \(L > 0\), temperature \(T = \beta^{-1} > 0\), and particle number \(N \in \Nat\) (writing \(N = n + 1\) whenever at least one particle is required). Let \(Q = [0, L)^D \subset \R^D\) be the fundamental cell of the \(D\)-dimensional torus of side \(L\), with lattice shifts \(L u \in (L\Z)^D\) for \(u \in \Z^D\) and shortest periodic distance
\begin{equation}\label{eq:torus-norm}
  \norm{z}_{\mathbb{T}_L} = \inf_{u \in \Z^D} \norm{z + L u},
  \qquad z \in \R^D,
\end{equation}
where \(\norm{\cdot}\) is the Euclidean norm on \(\R^D\). Measuring energy in units with \(\hbar^2 / (2m) = 1\) (kinetic energy \(-\Delta\) per particle), the free single-particle and \(N\)-particle heat kernels at imaginary time \(t > 0\) are
\begin{equation}\label{eq:free-kernel}
\begin{gathered}
  g_t(z) = (4\pi t)^{-D/2} \exp\!\left(-\frac{\norm{z}^2}{4t}\right),
  \qquad
  G_L^{\mathrm{per}}(t, z) = \sum_{u \in \Z^D} g_t(z + L u),
  \\
  G_t(X, Y) = \prod_{i=1}^N g_t(Y_i - X_i),
\end{gathered}
\end{equation}
for \(z \in \R^D\) and configurations \(X, Y \in (\R^D)^N\). The corresponding thermal de Broglie wavelength is \(\lambda_\beta = \sqrt{4\pi\beta} = \sqrt{4\pi / T}\).

\subsection{Interactions and periodic Dyson kernels}\label{subsec:model-dyson}

In two dimensions we treat radial pair potentials \(v : \R \to [0, \infty]\) evaluated at the shortest torus distance, specifically the unit-disk repulsion
\begin{equation}\label{eq:unit-disk}
  v_\rho(r) = \begin{cases}
    \rho^{-1}, & r \le 1,\\
    0, & r > 1,
  \end{cases}
  \qquad \rho > 0,
\end{equation}
which is held fixed during the volume limit \(L \to \infty\); our main high-density BKT and no-condensation theorems assume \(\rho \ge 1\), while the explicit high-temperature criterion in Theorem~\ref{thm:2d-normal}(1) allows any \(\rho > 0\). In three dimensions we consider general non-radial pair potentials \(v : \R^3 \to [0, \infty]\) satisfying the following repulsion hypotheses: \(v\) is measurable, even (\(v(-x) = v(x)\) for all \(x \in \R^3\)), uniformly bounded above by a finite constant \(A > 0\), and of finite range (there exists \(R > 0\) such that \(v(x) = 0\) whenever \(\norm{x} > R\)). We write
\begin{equation}\label{eq:strength}
  I = \int_{\R^3} v(x)\, dx \in [0, \infty)
\end{equation}
for the interaction integral. No radial symmetry, no lower bound near the origin, and no positivity of the Fourier transform \(\hat{v}\) are assumed. To keep the three-dimensional periodic pair interaction well defined for arbitrary \(L > 0\), we sum over all periodic images:
\begin{equation}\label{eq:pair-value}
  v_{\mathrm{per}, L}(z) = \sum_{u \in \Z^3} \frac{v(z + L u) + v(-(z + L u))}{2},
\end{equation}
which coincides with \(\sum_{u \in \Z^3} v(z + L u)\) for every even potential. In \(D = 2\) we set \(v_{\mathrm{per}, L}(z) = v(\norm{z}_{\mathbb{T}_L})\).

For each integer truncation \(m \in \Nat\) and \(X \in (\R^D)^N\), define the bounded pair-interaction energy
\begin{equation}\label{eq:cutoff-energy}
  U_m(X) = \frac{1}{2} \sum_{\substack{1 \le i, j \le N\\ i \neq j}} \min\bigl(v_{\mathrm{per}, L}(X_i - X_j),\, m\bigr).
\end{equation}
Because \(v\) is bounded and of finite range, \(v_{\mathrm{per}, L}\) is uniformly bounded at fixed \(L > 0\), so \(U_m\) equals the untruncated periodic pair energy for all sufficiently large \(m\) (and already for \(m = 1\) in the unit-disk gas~\eqref{eq:unit-disk} with \(\rho \ge 1\)). For any bounded measurable \(U : (\R^D)^N \to \R\), define the Dyson iterates \(K_{U,t}^{(0)} = G_t\) and
\begin{equation}\label{eq:dyson-series}
  K_{U,t}^{(k+1)}(X, Y)
  = -\int_0^t ds \int_{(\R^D)^N} G_s(X, Q')\, U(Q')\, K_{U,t-s}^{(k)}(Q', Y)\, dQ',
\end{equation}
together with the summed kernel \(K_{U,t}(X, Y) = \sum_{k=0}^\infty K_{U,t}^{(k)}(X, Y)\) and the monotone infimum \(K_t(X, Y) = \inf_{m \in \Nat} K_{U_m, t}(X, Y)\).

\subsection{Canonical partition function and physical observables}\label{subsec:model-obs}

For \(\pi \in S_N\) and integer winding lifts \(u = (u_1, \dots, u_N) \in (\Z^D)^N\), denote the lifted canonical weight and total winding vector by
\begin{equation}\label{eq:lift-trace}
  q(\pi, u) = \int_{Q^N} K_\beta\bigl(X,\, X \circ \pi + L u\bigr)\, dX,
  \qquad
  W(u) = \sum_{i=1}^N u_i \in \Z^D,
\end{equation}
where \((X \circ \pi + L u)_i = X_{\pi(i)} + L u_i\). For any real vector \(z \in \R^D\) and total phase twist angle \(\theta \in \R\), define the twisted canonical partition function
\begin{equation}\label{eq:twisted-Z}
  Z_N(\theta z)
  = \frac{1}{N!} \sum_{\pi \in S_N} \sum_{u \in (\Z^D)^N}
    \ee^{-\ii\theta (z \cdot W(u))}\, q(\pi, u),
\end{equation}
which agrees for \(z = e_1\) with the periodic coordinate-twisted Gibbs-kernel trace. Whenever \(\mathrm{Re}\, Z_N(\theta z) > 0\), the twisted free energy is \(F_N(\theta z) = -T \log \mathrm{Re}\, Z_N(\theta z)\), and the finite-volume directional superfluid fraction is defined by the second derivative at zero twist:
\begin{equation}\label{eq:stiffness-def}
  f_s(z) = \frac{L^2}{2 N} \left.\frac{d^2}{d\theta^2} F_N(\theta z)\right\vert_{\theta = 0},
  \qquad
  f_s = f_s(e_1).
\end{equation}
The zero-twist canonical expectation of a bounded (or integrable) observable \(F(\pi, u)\) is
\begin{equation}\label{eq:bose-mean}
  \E_N[F]
  = \frac{1}{N!\,\mathrm{Re}\, Z_N(0)} \sum_{\pi \in S_N} \sum_{u \in (\Z^D)^N} F(\pi, u)\, q(\pi, u).
\end{equation}
More generally, for a nonnegative measurable observable \(G(X, \pi, u)\) depending also on the initial configuration \(X \in Q^N\), we denote by
\begin{equation}\label{eq:joint-mean}
  \E_N[G]
  = \frac{1}{N!\,\mathrm{Re}\, Z_N(0)} \sum_{\pi \in S_N} \sum_{u \in (\Z^D)^N}
    \int_{Q^N} G(X, \pi, u)\, K_\beta\bigl(X,\, X \circ \pi + L u\bigr)\, dX
\end{equation}
its canonical expectation (evaluated in \([0, \infty]\) for unbounded nonnegative observables). For any subdivision \(j + 1 \ge 1\) of \([0, \beta]\) into time steps \(\Delta\tau = \beta/(j + 1)\), the corresponding multi-slice canonical law on \(S_N \times (Q^N)^{j+1}\) has density
\begin{equation}\label{eq:multislice-law}
  \frac{1}{N!\,\mathrm{Re}\, Z_N(0)}
  \prod_{s=0}^{j} \left[\sum_{w^{(s)} \in (\Z^D)^N} K_{\Delta\tau}\bigl(X^{(s)}, X^{(s+1)} + L w^{(s)}\bigr)\right]
\end{equation}
with respect to counting measure on \(S_N\) and Lebesgue measure \(\prod_{s=0}^{j} dX^{(s)}\) on \((Q^N)^{j+1}\), with periodic boundary identification \(X^{(j+1)} = X^{(0)} \circ \pi\) (which reduces to the spatial marginal of~\eqref{eq:joint-mean} at \(j = 0\)).
In particular, the winding-sector probability mass function is \(\Prob_N(W = w) = \E_N[\ind_{W(u) = w}]\) for \(w \in \Z^D\). For a subset \(E \subset \Z^D\) and permutation observable \(F : S_N \to \R\), we write \(\E_N[F;\, W \in E] = \E_N[F(\pi)\,\ind_{W(u) \in E}]\).

For \(N = n + 1 \ge 1\), opening one coordinate of the Bose-symmetrized trace gives the \(N\)-particle canonical one-body density matrix \(\gamma^{(N)}(x, y)\) (\(x, y \in \R^D\)):
\begin{equation}\label{eq:obdm}
  \gamma^{(N)}(x, y)
  = \frac{n + 1}{(n + 1)!\, Z_{n+1}(0)}
    \sum_{\pi \in S_{n+1}} \sum_{u \in (\Z^D)^{n+1}}
    \int_{Q^n} K_\beta\bigl((x, X),\, (y, X) \circ \pi + L u\bigr)\, dX,
\end{equation}
normalized to \(\int_Q \gamma^{(N)}(x, x)\, dx = N\); we abbreviate \(\gamma = \gamma^{(N)}\) whenever the physical particle number \(N = n + 1\) is fixed by context. For any measurable orbital \(\psi : \R^D \to \C\) with \(\int_Q \abs{\psi(x)}^2\, dx = 1\), its occupation is \(\langle \psi, \gamma \psi \rangle = \int_Q \int_Q \overline{\psi(x)}\,\gamma(x, y)\,\psi(y)\, dx\, dy\). Writing the \(k\)th spatial moment of \(\mathrm{Re}\,\gamma(0, y)\) as
\begin{equation}\label{eq:moments}
  M_k = \int_Q \norm{y}_{\mathbb{T}_L}^k \,\mathrm{Re}\,\gamma(0, y)\, dy
  \qquad (k \in \Nat),
\end{equation}
the zeroth moment \(n_0 = M_0\) equals the occupation of the normalized constant zero-momentum orbital \(\psi_0 \equiv L^{-D/2}\), and the second-moment correlation length in \(D = 2\) is \(\xi_2 = \sqrt{M_2 / (4 M_0)}\).

Retaining the physical permutation \(\pi \in S_N\), let \(O_\pi(i) = \{j : \pi\text{ joins } i \text{ and } j\}\) denote the cycle through label \(i \in \{1, \dots, N\}\). Define the tagged cycle length \(\ell_{\mathrm{tag}}(\pi) = \abs{O_\pi(1)}\), the longest cycle length \(\ell_{\max}(\pi) = \max_i \abs{O_\pi(i)}\), and, for \(N = n + 1 \ge 2\), the distinct-pair same-cycle probability
\begin{equation}\label{eq:pair-prob-def}
  P_2
  = \E_{n+1}\!\left[\frac{1}{(n + 1) n} \sum_{i=1}^{n+1} \bigl(\abs{O_\pi(i)} - 1\bigr)\right]
  = \E_{n+1}\!\left[\frac{\sum_C \abs{C}(\abs{C} - 1)}{N(N - 1)}\right],
\end{equation}
where the right-hand sum runs over all cycles \(C\) of \(\pi\). Let \(X^\downarrow(\pi) = (X_1^\downarrow, X_2^\downarrow, \dots)\) list the normalized cycle lengths \(\abs{C} / N\) in nonincreasing order, padded by zeros. As the limiting reference distribution, let \(U_1, U_2, \dots\) be independent \(\mathrm{Uniform}[0, 1]\) random variables on \([0, 1]^\Nat\), form the stick-breaking masses \(P_j = U_j \prod_{i < j} (1 - U_i)\), and let \(P^\downarrow\) be their decreasing rearrangement, whose distribution is the Poisson--Dirichlet law \(\PD(1)\)~\cite{Kingman1975}.

Finally, in three dimensions set the ideal critical thermal density and ideal critical temperature to
\begin{equation}\label{eq:ideal-tc}
  x_c = \sum_{k=1}^\infty (4\pi k)^{-3/2} = (4\pi)^{-3/2}\,\zeta(3/2),
  \qquad
  \Tid(\rho) = \left(\frac{\rho}{x_c}\right)^{2/3} = 4\pi\left(\frac{\rho}{\zeta(3/2)}\right)^{2/3}.
\end{equation}
For fixed \(\rho, T > 0\), write \(\mathcal{F}_\rho\) for the joint thermodynamic filter \(L \to \infty\), \(N / L^3 \to \rho\) over pairs \((L, N) \in \R \times \Nat_{\ge 1}\). Setting the finite-volume directional helicity response to
\begin{equation}\label{eq:Y-def}
  Y_{L,N}(z) = \frac{T}{L}\,\E_N\bigl[(z \cdot W)^2\bigr] = \frac{\E_N\bigl[(z \cdot W)^2\bigr]}{\beta L},
\end{equation}
we define the minimal-direction lower response envelope, maximal-direction upper response envelope, and corresponding transition boundaries by
\begin{align}
  Y_-(\rho, T) &= \liminf_{(L, N) \to \mathcal{F}_\rho} \inf_{\norm{z} = 1} Y_{L, N}(z),
  &
  Y_+(\rho, T) &= \limsup_{(L, N) \to \mathcal{F}_\rho} \sup_{\norm{z} = 1} Y_{L, N}(z),
  \label{eq:envelopes}\\
  T_-(\rho) &= \inf\bigl\{T > 0 : Y_-(\rho, T) = 0\bigr\},
  &
  T_+(\rho) &= \sup\bigl\{T > 0 : Y_+(\rho, T) > 0\bigr\}.
  \label{eq:boundaries}
\end{align}
We use the real-valued boundaries~\eqref{eq:boundaries} in the dilute regime below, where Theorem~\ref{thm:boundaries} proves that the defining sets are nonempty and respectively bounded below and above.

\subsection{Exact finite-volume identities and diamagnetic bounds}\label{subsec:model-identities}

Our first proposition collects the exact finite-volume properties that hold without any density or temperature restriction in both dimensions.

\begin{proposition}[Exact finite-volume Gibbs and diamagnetic identities]\label{prop:exact-fv}
Let \(L > 0\) and \(T > 0\). Assume either \(D = 2\) with the unit-disk interaction \(v_\rho\) (\(\rho \ge 1\)), or \(D = 3\) with any bounded, measurable, even, nonnegative, finite-range potential \(v\).
\begin{enumerate}
  \item \emph{Convergent positive kernel and diagonal density.} In \(D = 2\), for every \(N = n + 1 \ge 1\) and all \(X, Y \in (\R^2)^N\), the Dyson series with \(m = 1\) converges absolutely to \(K_\beta(X, Y)\) and satisfies \(0 < K_\beta(X, Y) \le G_\beta(X, Y)\). In both \(D = 2\) and \(D = 3\), for every \(N = n + 1 \ge 1\) and all \(x, y \in \R^D\), we have \(\gamma(x, x) = N / L^D\), \(\mathrm{Im}\,\gamma(x, y) = 0\), and \(0 \le \gamma(x, y) \le N / L^D\).
  \item \emph{Maximal constant orbital.} For every \(N = n + 1 \ge 1\), the constant orbital \(\psi_0 \equiv L^{-D/2}\) is \(L^2(Q)\)-normalized with \(\langle \psi_0, \gamma \psi_0 \rangle = n_0\), and every measurable \(\psi : \R^D \to \C\) with \(\int_Q \abs{\psi}^2 = 1\) satisfies \(\abs{\langle \psi, \gamma \psi \rangle} \le n_0\).
  \item \emph{Diamagnetic inequalities and winding-variance identity.} For every \(N \in \Nat\), every \(z \in \R^D\), and every \(\theta \in \R\), \(Z_N(\theta z)\) is real and strictly positive, coincides with the coordinate-twisted partition function at \(z = e_1\), and satisfies
  \begin{equation}\label{eq:diamagnetic}
    0 \le F_N(\theta z) - F_N(0) \le \frac{N}{L^2} \norm{z}^2 \theta^2.
  \end{equation}
  Moreover, for every \(N \ge 1\) and \(z \in \R^D\),
  \begin{equation}\label{eq:pollock-ceperley}
    f_s(z) = \frac{L^2 T}{2 N}\, \E_N\bigl[(z \cdot W)^2\bigr],
    \qquad
    0 \le f_s(z) \le \norm{z}^2,
  \end{equation}
  and in \(D = 2\) the response is isotropic: \(f_s(z) = \norm{z}^2 f_s(e_1)\). (For \(N = 0\), \(Z_0 \equiv 1\) and the formal ratio in~\eqref{eq:stiffness-def} vanishes by convention.)
  \item \emph{Gaussian winding comparison and Galilean boost.} For every \(N \ge 1\) and all \(w, b \in \Z^D\),
  \begin{equation}\label{eq:gauss-boost}
    0 \le \Prob_N(W = w) \le \exp\!\left(-\frac{\norm{w}^2 T L^2}{4 N}\right) \Prob_N(W = 0),
  \end{equation}
  and for any permutation observable \(F : S_N \to \R\) in \(D = 3\) (or \(F \equiv 1\) in \(D = 2\)),
  \begin{equation}\label{eq:boost-exact}
    \E_N[F;\, W = w + N b]
    = \exp\!\left(-\frac{(\norm{w + N b}^2 - \norm{w}^2)\, T L^2}{4 N}\right)
      \E_N[F;\, W = w].
  \end{equation}
  \item \emph{Pair-tagged cycle identity.} In \(D = 3\), for every \(N = n + 1 \ge 2\), \(P_2 = \E_{n+1}[\ell_{\mathrm{tag}} - 1] / n\) (with both sides vanishing by convention at \(n = 0\), i.e., \(N = 1\)).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
Positivity and free-kernel domination of \(K_\beta\) follow from the Feynman--Kac / Trotter approximation of the nonnegative pair interaction \(U_m \ge 0\). Symmetry under spatial reflection \(X \mapsto -X\), \(u \mapsto -u\) forces \(q(\pi, -u) = q(\pi, u)\), hence \(\mathrm{Im}\,Z_N(\theta z) = 0\). A common translation of all periodic lifts \(u_i \mapsto u_i + b\) separates the center-of-mass Gaussian factor and yields the exact Galilean boost identity~\eqref{eq:boost-exact}. Exponentially tilting the winding weights, comparing the shifted characteristic functions, and applying Fourier inversion yields the Gaussian upper comparison~\eqref{eq:gauss-boost} across all residue classes modulo \(N\). Positivity of the compensated winding transform and analytic continuation establish the all-angle diamagnetic free-energy bounds~\eqref{eq:diamagnetic}, while termwise differentiation of the twice-differentiable absolutely convergent winding series gives the variance identity~\eqref{eq:pollock-ceperley}. Translation invariance and nonnegativity of \(\gamma(x, y)\) yield \(\abs{\langle\psi, \gamma\psi\rangle} \le n_0\) by Cauchy--Schwarz, while relabeling symmetry across \(i \in \{1, \dots, n+1\}\) gives \(P_2 = \E_{n+1}[\ell_{\mathrm{tag}} - 1]/n\).
\end{proof}

\section{Near-Ideal Three-Dimensional Superfluid Stiffness}\label{sec:nearideal}

For any fixed bounded, measurable, even, nonnegative, finite-range potential \(v\) with \(I = \int_{\R^3} v > 0\), we control the twisted free energy throughout the fundamental cube \([-\pi, \pi]^3\), obtaining in particular a uniform positive lower bound on the directional superfluid fraction across all unit directions up to \((1 - \varepsilon)\Tid(\rho)\).

For comparison, Goel~\cite[Theorem~1.1]{Goel3D2026} proves a positive thermodynamic lower limit for the superfluid fraction at each fixed temperature below \((1 - \varepsilon)\Tid(\rho)\) and exponential decay above \((1 + \varepsilon)\Tid(\rho)\) for hard spheres and bounded radial repulsions (Section~\ref{subsec:intro-context}), bounding a conditional winding variance before revealing the pairing of incoming and outgoing paths along a closed route; the resulting lower bound may depend on \(\rho\) and \(T\). Here, by contrast, the exact same short-loop contact functional enters both the removal of an open chain and the insertion of a closed loop, supplying enough well-separated paths to bound the cost of a finite twist with a coefficient uniform in \(\rho\) and \(T\) after factoring out \(\rho L\) (while the box threshold \(L_0\) can still depend on both parameters).

\subsection{Statement of the near-ideal stiffness and boundary theorems}\label{subsec:nearideal-stmt}

\begin{theorem}[Uniform directional superfluid stiffness up to \((1 - \varepsilon)\Tid(\rho)\)]\label{thm:near-ideal}
Let \(v : \R^3 \to [0, \infty]\) be bounded, measurable, even, nonnegative, and of finite range with \(I = \int_{\R^3} v > 0\). Fix \(0 < \varepsilon < 1\) and set \(\Delta = 1 - (1 - \varepsilon)^{3/2}\). There exist constants \(\rho_0 > 0\) and \(c > 0\), depending only on \((v, \varepsilon)\), such that for every target density \(0 < \rho \le \rho_0\) and every temperature \(0 < T \le (1 - \varepsilon)\Tid(\rho)\), there exists \(L_0 = L_0(v, \varepsilon, \rho, T) > 0\) such that for all \(L \ge L_0\) and all particle numbers \(N = n + 1 \ge 1\) satisfying
\begin{equation}\label{eq:near-ideal-window}
  \left\lvert \frac{N}{\rho L^3} - 1 \right\rvert \le \frac{\Delta}{8},
\end{equation}
one has \(f_s(e_1) \ge c\), directional superfluid fraction \(f_s(z) \ge c\norm{z}^2\) for every \(z \in \R^3\), quadratic twist rigidity
\begin{equation}\label{eq:near-ideal-twist}
  F_N(\theta z) - F_N(0) \ge 2 c \rho L \norm{z}^2 \theta^2
  \qquad \text{for all } z \in \R^3,\ \theta \in \R \text{ with } \max_{1 \le i \le 3} \abs{\theta z_i} \le \pi,
\end{equation}
and for every direction \(z \in \R^3\) the directional winding response \(Y_{L,N}(z) = \E_N[(z \cdot W)^2]/(\beta L)\) satisfies
\begin{equation}\label{eq:near-ideal-response}
  c\rho\norm{z}^2
  \le Y_{L, N}(z)
  = 2\frac{N}{L^3} f_s(z)
  \le 2\frac{N}{L^3} \norm{z}^2.
\end{equation}
\end{theorem}

Notice that the relative particle-number window \(\Delta / 8 < 1/8\) guarantees \(N / L^3 \ge \tfrac{7}{8}\rho > \rho / 2\), and that the uniformity constant \(c = c(v, \varepsilon)\) is independent of \(\rho \le \rho_0\), \(T \le (1 - \varepsilon)\Tid(\rho)\), \(L \ge L_0\), \(N\), and the direction \(z\). Combining Theorem~\ref{thm:near-ideal} with the uniform normal-phase decay above \((1 + \varepsilon)\Tid(\rho)\) (Theorem~\ref{thm:normal-3d} below) yields sharp thermodynamic control of the directional helicity envelopes \(Y_\pm(\rho, T)\) in~\eqref{eq:envelopes} and transition boundaries \(T_\pm(\rho)\) in~\eqref{eq:boundaries}.

\begin{theorem}[Thermodynamic helicity envelopes and convergence of response boundaries]\label{thm:boundaries}
Let \(v : \R^3 \to [0, \infty]\) be bounded, measurable, even, nonnegative, and of finite range with \(I = \int_{\R^3} v > 0\).
\begin{enumerate}
  \item For all \(\rho > 0\) and \(T > 0\), the thermodynamic envelopes~\eqref{eq:envelopes} satisfy
  \begin{equation}\label{eq:env-order}
    0 \le Y_-(\rho, T) \le Y_+(\rho, T) \le 2\rho.
  \end{equation}
  Moreover, for every \(0 < \varepsilon < 1\) there exist \(\rho_0 > 0\) and \(c > 0\) (depending only on \(v, \varepsilon\)) such that for all \(0 < \rho \le \rho_0\) and all \(T > 0\):
  \begin{align}
    T \le (1 - \varepsilon)\Tid(\rho) &\implies Y_-(\rho, T) \ge c\rho, \label{eq:env-low}\\
    T \ge (1 + \varepsilon)\Tid(\rho) &\implies Y_-(\rho, T) = Y_+(\rho, T) = 0. \label{eq:env-high}
  \end{align}
  \item For every \(0 < \varepsilon < 1\), for all sufficiently small \(\rho > 0\) the boundary sets \(\{T > 0 : Y_-(\rho, T) = 0\}\) and \(\{T > 0 : Y_+(\rho, T) > 0\}\) are nonempty and respectively bounded below and bounded above, and the boundaries~\eqref{eq:boundaries} satisfy
  \begin{equation}\label{eq:boundary-squeeze}
    0 < (1 - \varepsilon)\Tid(\rho) \le T_-(\rho) \le T_+(\rho) \le (1 + \varepsilon)\Tid(\rho).
  \end{equation}
  Consequently, both directional stiffness boundaries converge in ratio to the ideal critical temperature:
  \begin{equation}\label{eq:boundary-ratio}
    \lim_{\rho \downarrow 0} \frac{T_-(\rho)}{\Tid(\rho)} = 1,
    \qquad
    \lim_{\rho \downarrow 0} \frac{T_+(\rho)}{\Tid(\rho)} = 1.
  \end{equation}
\end{enumerate}
\end{theorem}

The middle inequality \(T_-(\rho) \le T_+(\rho)\) in~\eqref{eq:boundary-squeeze} requires no monotonicity assumption in temperature: if \(T_+(\rho) < T_-(\rho)\), any intermediate temperature \(t \in (T_+(\rho), T_-(\rho))\) would simultaneously satisfy \(Y_+(\rho, t) = 0\) (by definition of \(T_+\)) and \(Y_-(\rho, t) > 0\) (by definition of \(T_-\)), contradicting \(Y_- \le Y_+\). Neither boundary need be attained as a maximum or minimum at fixed \(\rho\).

\subsection{Short-cycle tails and near-ideal long-cycle packing}\label{subsec:nearideal-packing}

The central obstacle to extending superfluid stiffness up to \((1 - \varepsilon)\Tid(\rho)\) is that close to \(\Tid(\rho)\) a large fraction \(d_c / \rho \approx (1 - \varepsilon)^{3/2}\) of the particles sit on short thermal cycles. A naive lower bound on total local density therefore fails to separate particles on long cycles from thermal short-cycle background. We resolve this by establishing three progressively sharper local estimates: exponential upper tails on short-cycle counts retaining the exact ideal thermal density \(d_c = x_c T^{3/2}\), exponential bounds on close-pair packing losses all the way up to \(d_c \le d\), and an exponentially small shortage probability for well-separated initial points on long physical cycles throughout the near-ideal band.

\begin{theorem}[Short-cycle tails and near-ideal local long-cycle supply]\label{thm:near-ideal-tools}
\leavevmode
\begin{enumerate}
  \item \emph{Local and global short-cycle tails.} Fix \(\varepsilon > 0\), \(C \ge 0\), and \(r > 0\). There exists \(\delta > 0\) such that for every repulsive \(v\) with \(I > 0\), every \(d, T > 0\) with \(x_c T^{3/2} \le d\) and \(d I^3 \le \delta\), and every integer \(B \ge 1\) satisfying \(4(3 + r)(d I / T) B \le C + \log B\), there exists \(L_0 \ge 1\) such that for all \(L \ge L_0\), \(N \le d L^3\), every measurable \(L\)-periodic function \(0 \le f \le 1\) with \(V = \int_Q f\), and every \(a \in \R\),
  \begin{equation}\label{eq:local-short-cycles}
    \Prob_N\!\left(\sum_{i=1}^N f(X_i)\,\ind_{\abs{O_\pi(i)} \le B} \ge a\right)
    \le \exp\!\left(r \frac{d I}{T} \bigl(V (x_c T^{3/2} + \varepsilon d) - a\bigr)\right).
  \end{equation}
  Applying~\eqref{eq:local-short-cycles} with tolerance \(\varepsilon / 2\) and \(f \equiv 1\) gives
  \begin{equation}\label{eq:global-short-cycles}
    \Prob_N\!\left(\sum_{i=1}^N \ind_{\abs{O_\pi(i)} \le B} \ge (x_c T^{3/2} + \varepsilon d) L^3\right)
    \le \exp\!\left(-\frac{r \varepsilon}{2} \frac{d I}{T} (d L^3)\right).
  \end{equation}
  \item \emph{Critical-density close-pair packing loss.} Fix repulsive \(v\) with \(I > 0\). There exist \(B \ge 1\) and \(H \ge 4\) such that for every \(A \ge H\) and \(\varepsilon > 0\), there exist \(d_0, \delta > 0\) such that whenever \(0 < d \le d_0\), \(B d \le \min(1, T)\), and \(x_c T^{3/2} \le d\), there exists \(L_0 \ge 1\) with the following property: for every \(L \ge L_0\), \(n \le d L^3\), \(m \ge 1\), \(b > 0\) with \(d b^3 \le \delta\), and centers \(O_1, \dots, O_m \in \R^3\) whose torus open balls of radius \(4 R\) (\(R = A / \sqrt{d}\)) are pairwise disjoint, writing \(N_j(X)\) for the number of particles in the torus \(2R\)-ball around \(O_j\) and \(M_j(X)\) for the maximum cardinality of a pairwise \(b\)-separated subset thereof,
  \begin{equation}\label{eq:critical-packing}
    \E_n\!\left[\exp\!\left(\frac{d I}{2 T} \sum_{j=1}^m \bigl(N_j(X) - M_j(X)\bigr)\right)\right]
    \le \exp\!\left(\frac{d I}{2 T}\, \varepsilon m d R^3\right).
  \end{equation}
  \item \emph{Near-ideal local long-cycle supply.} Fix repulsive \(v\) with \(I > 0\), \(0 < \varepsilon < 1\), and \(\vartheta > 0\), and put \(\Delta = 1 - (1 - \varepsilon)^{3/2}\). There exist constants \(d_0, \zeta, u, c, \delta > 0\) and \(A \ge 4\) such that whenever \(0 < d \le d_0\), \(T > 0\), \(\vartheta d \le T^{3/2}\), \(T \le (1 - \varepsilon)\Tid(d)\), and \(k \ge 1\) satisfies \(k d / T \le \delta\), there exists \(L_0 \ge 1\) such that for all \(L \ge L_0\), all \(n\) with \(\abs{n / (d L^3) - 1} \le \Delta / 8\), all \(m \ge 1\), all \(0 < b \le 2 R\) (\(R = A/\sqrt{d}\)) with \(d b^3 \le \zeta\), and all centers \(O_1, \dots, O_m\) with Euclidean \(R\)-balls contained in \(Q\) and torus \(4R\)-balls pairwise disjoint, writing \(\mathcal{A}_{m, u, k, b}\) for the event that there exists a label set \(S \subseteq \{1, \dots, n\}\) with \(\abs{S} \ge m u / \sqrt{d}\) such that every \(i \in S\) satisfies \(\abs{O_\pi(i)} > k\) and \(X_i \in \bigcup_{j=1}^m B_{\mathbb{T}_L}(O_j, 2R)\), and every distinct \(i, l \in S\) satisfy \(\norm{X_i - X_l}_{\mathbb{T}_L} \ge b\),
  \begin{equation}\label{eq:near-ideal-packing}
    \Prob_n\!\left(\mathcal{A}_{m, u, k, b}^{\mathrm{c}}\right)
    \le \exp\!\left(-c \frac{d}{T} \frac{m u}{\sqrt{d}}\right).
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Matched open-chain and short-loop comparison}\label{subsec:nearideal-comparison}

We now outline the proof of Theorems~\ref{thm:near-ideal-tools}(3) and~\ref{thm:near-ideal}. For temperatures \(T^{3/2} \le \vartheta \rho\), Theorem~\ref{thm:thermal-simultaneous} of Section~\ref{sec:simultaneous} already yields uniform directional stiffness and quadratic twist rigidity. On the remaining near-ideal band \(\vartheta \rho \le T^{3/2}\) and \(T \le (1 - \varepsilon)\Tid(\rho)\), introduce the ceiling density \(d = (1 + \Delta / 4)\rho\), margin \(e = \Delta / 256\), and dimensionless parameter \(u = d / T\). Because \(d_c = x_c T^{3/2} \le (1 - \Delta)\rho\), the window~\eqref{eq:near-ideal-window} places the actual density strictly between \(d_c\) and \(d\):
\begin{equation}\label{eq:near-ideal-band}
  d_c \le d \le \frac{2}{\vartheta} T^{3/2},
  \qquad
  \max\bigl(d / 2,\, d_c + 35 e d\bigr) \le \frac{N}{L^3} \le (1 - 4 e) d.
\end{equation}
In this band, \(u \sqrt{\beta} = d / T^{3/2} \in [x_c, 2/\vartheta]\) stays of order unity while \(u = d / T \to 0\) as \(d \downarrow 0\).

The global short-cycle tail~\eqref{eq:global-short-cycles} ensures that for any fixed \(K > 0\) and \(k u \le 2 K\), with exponentially high probability a definite positive fraction of all \(N\) particles belong to cycles strictly longer than \(k\). To convert this global supply into the local lower tail~\eqref{eq:near-ideal-packing} inside prescribed balls, we compare removing an open \(k\)-leg chain against inserting a closed cycle on the same finite even imaginary-time grid. Let \(\nu_q\) be the measure summing the free loop measures over cycle lengths \(j = 1, \dots, q\), each weighted by its internal interaction factor and divided by \(j\). For a trajectory \(X\), write \(A(X)\) for its self-interaction and \(V(X, \omega)\) for its pair repulsion against a short loop \(\omega\), and define
\begin{equation}\label{eq:shared-B}
\begin{gathered}
  H_X(\omega) = 1 - \ee^{-V(X, \omega)},
  \qquad
  B(X) = \int H_X(\omega)\, d\nu_q(\omega),
  \\
  D(X, Y) = \int H_X(\omega)\, H_Y(\omega)\, d\nu_q(\omega).
\end{gathered}
\end{equation}
Crucially, the exact same short-loop contact functional \(B(X)\) governs both directions of the comparison without assuming any independence among the physical short cycles: expanding the product removing contacts with actual short cycles and marking one loop yields the integral of \(H_X \ee^{-V(Y, \omega)}\) against \(\nu_q\), which equals \(B(X) - D(X, Y)\), while each additional short cycle perturbs the integral by at most \(2 I q u\).

Equip an open \(k\)-leg chain \(X\) with the reweighted measure \(\ee^{-A(X) - B(X)}\) and let \(S\) denote its row integral with fixed initial point (independent of the starting point by translation and inversion symmetry). Writing \(x_N = \log(Z_{N-1}(0) / Z_N(0))\) for the continuous-time one-particle log ratio, we prove that for any prescribed amplitude \(P > 0\), choosing first \(K\) sufficiently large and then \(\delta > 0\) sufficiently small forces
\begin{equation}\label{eq:paid-budget}
  K \le k u \le 2 K,\quad 1 \le q \le k,\quad q u \le \delta
  \implies
  S \ge P \ee^{-k x_N}
\end{equation}
in large boxes on fine even time grids. Indeed, matching nearby labels on cycles longer than \(k\) (excluding each label's first \(k\) successors and predecessors) and conditionally integrating one leg at its midpoint produces an expected pair interaction of at least \(c_1 u N\) with \(c_1\) independent of \(K\), while the canonical expectation of the summed per-label double-contact error is bounded by \(\eta u N\) for arbitrarily small prescribed \(\eta > 0\) once \(q u \le \delta\) is sufficiently small; summing over chain starting points multiplies both the contact gain and this averaged error bound by \(k\). Choosing a finite truncation order \(p \in \Nat\) for the reverse short-loop exponential series after \(K\) and then making \(q u \le \delta\) small enough that \(2 I p q u \le 1\), comparing marked sums across particle numbers \(N + k\) through \(N + k + 2 p q\) (using the adjacent-ratio increment bound of Theorem~\ref{thm:cold-dilute}(2), which yields \(Z_m \ge \ee^{-k x_N - 4} Z_N\) across the window) then contradicts \(3(p q + 1) > 2 p q + 1\) whenever \(S < P \ee^{-k x_N}\).

\subsection{Ball confinement and fixed-particle extraction}\label{subsec:nearideal-extract}

Choosing \(P\) large enough to absorb the geometric loss of confining a chain inside a ball of radius \(A_0 / \sqrt{d}\), the closed trace of \(h\) concatenated confined chains (\(h\) a power of two) is bounded below by \((\chi P \ee^{-k x_N})^h\) for a universal geometric constant \(\chi > 0\). Cutting one or two chains controls the seam repulsion per concatenated chain across neighboring chains by \(O(\sqrt{k / \beta})\) and across non-adjacent chains by \(O(h k \sqrt{d})\), both of which vanish as \(d \downarrow 0\) when \(\beta^{1/8} \le h \le 2 \beta^{1/8}\). The resulting inserted cycle has length \(\ell = h k > q\) fixed prior to the box size \(L\), and its repulsion against external long legs is controlled solely by the time those legs spend inside the ball.

Let \(W_q\) sum, over all labels lying on cycles strictly longer than \(q\), the fraction of time-grid slices spent inside the union of \(m\) disjoint balls. Because inserting or removing short loops of length \(\le q\) leaves \(W_q\) invariant, restoring the short loops yields an insertion comparison between two finite sums of canonical partition functions. To extract the exact fixed-\(N\) coefficient without passing to a grand-canonical ensemble, introduce a piecewise-linear logarithmic weight in particle number that vanishes at \(N\), with slope \(4 I u\) to the left and \(\mu_* - a\) to the right, where \(a = \alpha u\), \(b' = B_0 \sqrt{d}\), \(J = N + \lceil m / (8 b') \rceil\), and \(\mu_* = \min_{N \le i < J + \ell} \log(Z_i / Z_{i+1})\). The upper density margin \(4 e d\) in~\eqref{eq:near-ideal-band} keeps every shifted particle number inside the comparison interval for large \(L\), causing the weighted partition functions to decay geometrically away from \(N\) and yielding
\begin{equation}\label{eq:grid-W-bound}
  Z_{N, \mathrm{grid}}\bigl[\ee^{-a W_q}\bigr] \le \ee^{-a m / (16 b')} Z_N(0).
\end{equation}
Rotating the time-grid origin (passing across the periodic boundary via \(\pi\)) averages the large-displacement errors without paying a factor equal to the number of slices; removing the time discretization at fixed \(N\) and combining with the critical packing bound~\eqref{eq:critical-packing} establishes~\eqref{eq:near-ideal-packing}.

Finally, fixing \(\delta / 2 \le q u \le \delta\) and choosing \(f = \lfloor \kappa \sqrt{d} / T \rfloor\) groups of paths per site before sending \(L \to \infty\), displacement estimates, endpoint packing, and multi-slice trajectory confinement convert the separated long-cycle labels~\eqref{eq:near-ideal-packing} into separated confined path segments, which then enter the contact-screened many-path twist construction detailed in Section~\ref{subsec:sim-proof}. This yields \(F_N(\theta z) - F_N(0) \ge a_2 d L \norm{z}^2 \theta^2\) on \(\abs{\theta z_i} \le \pi\); since \(d \ge \rho\), setting \(c = \tfrac{1}{2}\min\{a_1, a_2\}\) (where \(a_1\) is the twist coefficient from Theorem~\ref{thm:thermal-simultaneous}) proves Theorem~\ref{thm:near-ideal}. Combining~\eqref{eq:near-ideal-response} with Theorem~\ref{thm:normal-3d} immediately implies Theorem~\ref{thm:boundaries}.

\section{Simultaneous Three-Dimensional Order Across Dilute Regimes}\label{sec:simultaneous}

While Theorem~\ref{thm:near-ideal} pushes superfluid stiffness all the way to \((1 - \varepsilon)\Tid(\rho)\), deeper inside the condensed phase we prove simultaneous density- and temperature-uniform lower bounds for directional superfluid stiffness, Penrose--Onsager Bose--Einstein condensation, and macroscopic Feynman exchange cycles, together with pointwise off-diagonal long-range order, canonical chemical-potential scaling, and detailed winding-sector laws.

\subsection{Thermal-scale simultaneous order and local structure}\label{subsec:sim-thermal}

Throughout this section, let \(v : \R^3 \to [0, \infty]\) be bounded, measurable, even, nonnegative, and of finite range with \(I = \int_{\R^3} v > 0\).

\begin{theorem}[Uniform simultaneous order on the thermal scale \(T^{3/2} \le \vartheta d\)]\label{thm:thermal-simultaneous}
Fix \(v\) as above. There exist constants \(\vartheta, d_0, a, b_0, \eta > 0\), depending only on \(v\), such that for every \(0 < d \le d_0\) and every \(T > 0\) satisfying \(T^{3/2} \le \vartheta d\), there exists \(L_0 = L_0(v, d, T) > 0\) such that for all \(L \ge L_0\) and all \(N = n + 1\) with \(d L^3 / 2 \le N \le 2 d L^3\):
\begin{enumerate}
  \item \emph{Uniform directional stiffness and twist rigidity:} \(f_s(e_1) \ge a / 2\), \(f_s(z) \ge (a/2)\norm{z}^2\) for all \(z \in \R^3\), and \(F_N(\theta z) - F_N(0) \ge a d L \norm{z}^2 \theta^2\) for all \(\theta \in \R\) with \(\max_i \abs{\theta z_i} \le \pi\).
  \item \emph{Macroscopic Bose--Einstein condensation:} the zero-momentum occupation (maximal among all \(L^2\)-normalized measurable orbitals by Proposition~\ref{prop:exact-fv}(2)) satisfies \(n_0 \ge b_0 N\).
  \item \emph{Macroscopic physical exchange cycles:}
  \begin{equation}\label{eq:thermal-cycles}
    P_2 \ge \frac{\eta^2}{2},
    \qquad
    \Prob_N(\ell_{\mathrm{tag}} \ge \eta N) \ge \eta,
    \qquad
    \Prob_N(\ell_{\max} \ge \eta N) \ge \eta.
  \end{equation}
\end{enumerate}
\end{theorem}

The temperature ceiling \(T^{3/2} \le \vartheta d\) is a fixed potential-dependent fraction \((\vartheta x_c)^{2/3}\Tid(d)\) of the ideal critical temperature, and the positive lower bounds \((a, b_0, \eta)\) are completely independent of \(d\) and \(T\). Theorem~\ref{thm:thermal-simultaneous} synthesizes a hierarchy of canonical chemical-potential and local-structure estimates that are of independent interest and are also used in Section~\ref{sec:nearideal}.

\begin{proposition}[Canonical chemical potential and local confined-segment supply]\label{prop:thermal-chem-local}
Fix repulsive \(v\) with \(I > 0\).
\begin{enumerate}
  \item \emph{All-temperature chemical-potential upper bound (including \(I = 0\)).} For any repulsive \(v\) (allowing \(I = 0\)) and any \(d, T > 0\), let \(z_{\mathrm{id}} \in (0, 1]\) satisfy \(\sum_{j=1}^\infty (4\pi j)^{-3/2} z_{\mathrm{id}}^j = \min(d / T^{3/2}, x_c)\). Then for every \(\varepsilon > 0\) and all sufficiently large \(L \ge L_0\) with \(N = n + 1 \le d L^3\),
  \begin{equation}\label{eq:thermal-chem-upper}
    T \log\frac{Z_n(0)}{Z_{n+1}(0)} \le T \log z_{\mathrm{id}} + 2 d I + \varepsilon.
  \end{equation}
  \item \emph{Open-chain repulsion loss and uniform chemical potential below \(T_{\mathrm{id}}\).} There exists \(a_0 > 0\) such that for \(0 < T \le 1\), \(L > 0\), and \(n, j \in \Nat\),
  \begin{equation}\label{eq:chain-loss}
    Z_{n+2j+1}(0)\,\gamma^{(n+2j+1)}(x, y)
    \le \sum_{i=0}^{2j-1} G_L^{\mathrm{per}}\!\left(\frac{i+1}{T}, y - x\right) Z_{n+2j-i}(0)
        + \ee^{-a_0 \sqrt{T}\, j} Z_{n+1}(0) \frac{n + 1}{L^3},
  \end{equation}
  using the periodic single-particle heat kernel \(G_L^{\mathrm{per}}\) in~\eqref{eq:free-kernel}. Incorporating bridge repulsion around a removed particle yields a constant \(b \in (0, 1/2]\) such that for \(0 < d \le 1\), \(L \ge T^{-1/2}\), \(d T^{-3/2} \ge 32\), \(k d / T \ge 1\), and \(n + k + 1 \ge d L^3\),
  \begin{equation}\label{eq:density-return}
    (1 + b) Z_{n+k+1}(0)\frac{n + k + 1}{L^3}
    \le 2 \sum_{i=0}^{k-1} G_L^{\mathrm{per}}\!\left(\frac{i+1}{T}, 0\right) Z_{n+k-i}(0)
        + Z_{n+1}(0)\frac{n + 1}{L^3}.
  \end{equation}
  Consequently, for every \(0 < \varepsilon < 1\): (i) there exists \(a_1 = a_1(v, \varepsilon) > 0\) such that for all \(0 < d \le D\), \(0 < T \le 1\), and \(x_c T^{3/2} \le (1 - \varepsilon) d\), large boxes \(L \ge L_0\) with \(N/L^3 \in [d, D]\) satisfy \(T \log(Z_n / Z_{n+1}) \ge a_1 T^{3/2}\); and (ii) there exist \(d_0, a > 0\) (depending on \(v, \varepsilon\)) such that for \(0 < d \le D \le d_0\), \(T > 0\), \(\eta > 0\), and \(x_c T^{3/2} \le (1 - \varepsilon) d\), large boxes \(L \ge L_0\) with \(\rho = N / L^3 \in [d, D]\) satisfy
  \begin{equation}\label{eq:uniform-chem}
    a \rho \le T \log\frac{Z_n(0)}{Z_{n+1}(0)} \le (2 I + \eta)\rho.
  \end{equation}
  \item \emph{Local density moments and confined permutation segments.} Writing \(S_f(X) = \sum_{i=1}^n f(X_i)\):
  \begin{itemize}
    \item[(a)] \emph{Upper exponential moment:} for every \(c > 0\), there exist \(b \ge 1\) and \(A, R_1 > 0\) such that whenever \(d, T > 0\), \(b d \le \min(1, T)\), and \(x_c T^{3/2} \le d\), there exists \(L_0 \ge 1\) such that for all \(L \ge L_0\), \(n \le d L^3\), \(s \ge A/\sqrt{d}\), any finite Borel measure \(\nu\) on \(\R^3\), and any measurable \(f : \R^3 \to [0, 1]\) obeying \(f(p) \le \int \ind_{\{\norm{p - z}_{\mathbb{T}_L} < s\}}\, d\nu(z)\) for all \(p\), \(\E_n[\ee^{(c d / T) S_f}] \le \exp((c d / T) R_1 d s^3 \nu(\R^3))\).
    \item[(b)] \emph{Lower exponential moment:} there exist \(b \ge 1\) and \(d_0, \vartheta, \delta, u, B_1 > 0\) such that whenever \(0 < d \le d_0\), \(b d \le T\), and \(T^{3/2} \le \vartheta d\), there exists \(L_0 \ge 1\) such that for all \(L \ge L_0\), \(d L^3 / 2 \le n \le 2 d L^3\), any \(m \in \Nat\), centers \(O_1, \dots, O_m\) with Euclidean \(B_1/\sqrt{d}\)-balls contained in \(Q\), and any measurable \(f : \R^3 \to [0, 1]\) obeying \(\sum_{j=1}^m \ind_{\{\norm{p - O_j}_{\mathbb{T}_L} < B_1/\sqrt{d}\}} \le f(p)\) for all \(p\), \(\E_n[\ee^{-(\delta d / T) S_f}] \le \exp(-(\delta d / T) m u / \sqrt{d})\).
    \item[(c)] \emph{Thermal close-pair packing:} there exist \(B_2 \ge 1\) and \(H \ge 4\) such that for every \(A \ge H\) and \(\varepsilon > 0\) there exist \(\vartheta, \delta > 0\) such that whenever \(d, T > 0\), \(B_2 d \le \min(1, T)\), and \(T^{3/2} \le \vartheta d\), there exists \(L_0 \ge 1\) such that for all \(L \ge L_0\), \(n \le d L^3\), \(m \ge 1\), \(b_s > 0\) with \(d b_s^3 \le \delta\), and centers \(O_1, \dots, O_m\) with pairwise disjoint torus \(4R\)-balls (\(R = A/\sqrt{d}\)), the close-pair deletion count obeys~\eqref{eq:critical-packing}.
    \item[(d)] \emph{Thermal long-cycle packing:} for every \(C \ge 0\), there exist \(B_3 \ge 1\), \(A \ge 4\), and \(d_0, \vartheta, \zeta, u, c > 0\) such that whenever \(0 < d \le d_0\), \(B_3 d \le T\), \(T^{3/2} \le \vartheta d\), and \(k \ge 1\) satisfies \(16 (d I / T) k \le C + \log k\), there exists \(L_0 = L_0(d, T, k) \ge 1\) such that for all \(L \ge L_0\), \(d L^3 / 2 \le n \le d L^3\), \(m \ge 1\), \(0 < b_s \le 2R\) (\(R = A/\sqrt{d}\)) with \(d b_s^3 \le \zeta\), and centers \(O_1, \dots, O_m\) with Euclidean \(R\)-balls contained in \(Q\) and pairwise disjoint torus \(4R\)-balls, the probability that no label set \(S \subseteq \{1, \dots, n\}\) of size \(\abs{S} \ge m u / \sqrt{d}\) has \(\abs{O_\pi(i)} > k\), \(X_i \in \bigcup_{j=1}^m B_{\mathbb{T}_L}(O_j, 2R)\), and pairwise \(b_s\)-separated positions is at most \(\exp(-c (d/T)(m u / \sqrt{d}))\).
    \item[(e)] \emph{Multi-slice confined segments:} there exist \(B_4 \ge 1\), \(A \ge 4\), and \(d_0, \vartheta, \zeta, x, c > 0\) such that for every \(0 < s \le 1\) there exists \(\delta > 0\) such that whenever \(0 < d \le d_0\), \(B_4 d \le T\), \(T^{3/2} \le \vartheta d\), and \(k \in \Nat\) satisfies \((k + 1) d / T \le \delta\), there exists \(L_0 \ge 1\) (independent of the slice count \(j + 1\)) such that for all \(L \ge L_0\), \(d L^3 / 2 \le n \le d L^3\), \(m \ge 1\), \(0 < b_s \le 1/\sqrt{d}\) with \(d b_s^3 \le \zeta\), and centers \(O_1, \dots, O_m\) whose Euclidean \(R\)-balls lie in \(Q\) and whose open torus \(8R\)-balls (\(R = A/\sqrt{d}\)) are pairwise disjoint, uniformly over every subdivision \(j + 1 \ge 1\), the failure probability is at most \(\exp(-c (d/T)(m / \sqrt{d}))\) for the existence of a label set \(S \subseteq \{1, \dots, n\}\) with \(\abs{S} \ge x m / \sqrt{d}\) on cycles \(> k + 1\) whose initial positions lie in \(\bigcup_l B_{\mathbb{T}_L}(O_l, 2R)\), whose endpoints at step \(k + 1\) lie within \(s/\sqrt{d}\) of their start, whose positions along every leg \(r = 0, \dots, k\) at every slice \(u = 0, \dots, j\) stay within \(s/\sqrt{d}\) of their start, whose initial positions and step-\((k+1)\) endpoints are each pairwise \(b_s\)-separated, and which admit a disjoint-segment subset \(U \subseteq S\) satisfying \(\abs{S} \le (2k + 3)\abs{U}\). (The single-slice variant for \(k \ge 1\) with \(k d / T \le \delta\) gives the analogous bound with factor \(2k + 1\).)
  \end{itemize}
\end{enumerate}
\end{proposition}

\subsection{Cold dilute regime and winding-sector structure}\label{subsec:sim-cold}

Specializing to temperatures bounded by an arbitrary fixed multiple of the density, \(0 < T \le A d\), strengthens Theorem~\ref{thm:thermal-simultaneous} in three directions: the box threshold becomes a single dimensionless healing-length condition \(L \sqrt{I d} \ge K\), the one-body density matrix acquires a uniform pointwise lower bound \(\gamma(x, y) \ge c d\) across all pairs \((x, y)\) (off-diagonal long-range order), and we obtain complete control of the canonical free energy, particle removal cost, and central, rare, linear, and Galilean-boosted winding sectors.

\begin{theorem}[Cold dilute order and winding-sector laws]\label{thm:cold-dilute}
Fix repulsive \(v\) with \(I > 0\) and any \(A > 0\).
\begin{enumerate}
  \item \emph{Single scaled box threshold and full rigidity.} There exist \(d_0, a, c, u > 0\) such that for every \(H > 0\) there exists \(K > 0\) with the following property: whenever \(0 < d \le d_0\), \(0 < T \le A d\), \(L \sqrt{I d} \ge K\), and \(d L^3 / 2 \le N = n + 1 \le 2 d L^3\), one simultaneously has
  \begin{equation}\label{eq:cold-order}
    f_s(z) \ge \frac{a}{2}\norm{z}^2,
    \qquad
    c d \le \gamma(x, y) \le \frac{N}{L^3}\ \ (\forall x, y),
    \qquad
    \frac{c}{2} N \le n_0 \le N,
  \end{equation}
  macroscopic cycles \(P_2 \ge u^2 / 2\), \(\Prob_N(\ell_{\mathrm{tag}} \ge u N) \ge u\), \(\Prob_N(\ell_{\max} \ge u N) \ge u\), and the truncated twist bound \(F_N(\theta z) - F_N(0) \ge \min(H L \sqrt{I d}\, T,\, a d L \norm{z}^2 \theta^2)\) for \(\max_i \abs{\theta z_i} \le \pi\). Allowing a box threshold \(L_0(v, A, d, T)\) removes the truncation and yields the full quadratic bound \(F_N(\theta z) - F_N(0) \ge a d L \norm{z}^2 \theta^2\) on \(\max_i \abs{\theta z_i} \le \pi\).
  \item \emph{Thermodynamic scaling.} For any fixed \(d, T > 0\) and \(L \ge \max(1, T^{-1/2})\) with \(n + 2 \le d L^3\), adjacent partition ratios obey the one-sided bound \(Z_{n+1}/Z_{n+2} \le Z_n/Z_{n+1} + C / L^3\) (with \(C = C(v, d, T) > 0\)). Moreover, there exist positive constants \(d_0, a_1, C_1, a_2, C_2, a_3, C_3, H > 0\) and \(0 < \alpha \le 1/8\) (depending only on \(v, A\)) such that for every \(0 < d \le d_0\) and \(0 < T \le A d\), there exists \(L_0 = L_0(v, A, d, T) > 0\) such that for all \(L \ge L_0\), all \(d L^3 / 2 \le N \le 2 d L^3\), and all removal sizes \(i \in \Nat\) satisfying \(H / \sqrt{d} \le i \le \alpha d L^3\), the free energy, mesoscopic-to-extensive removal cost, and one-particle chemical potential obey
  \begin{equation}\label{eq:cold-thermo}
  \begin{gathered}
    a_1 d^2 L^3 \le F_N(0) \le C_1 d^2 L^3,
    \qquad
    a_2 d i \le F_N(0) - F_{N-i}(0) \le C_2 d i,
    \\
    a_3 d \le F_N(0) - F_{N-1}(0) \le C_3 d.
  \end{gathered}
  \end{equation}
  \item \emph{Winding-sector mass and pinned macroscopic cycles.} Write \(B = d L / T\), \(X = L \sqrt{I d}\), \(W_C = \sum_{i \in C} u_i\) for the winding of a cycle \(C\), and \(\mathcal{R}_{L,q,b} = \{\exists C : L \norm{W_C - \abs{C} b} > q \abs{C}\}\) for the speed-deviation event relative to boost \(b \in \Z^3\).
  \begin{itemize}
    \item \emph{Gaussian bounds and joint winding event:} there exist \(d_0, a_0, a_1, c, C, C', h, u_0, r_0 > 0\) (depending only on \(v, A\)) such that for \(0 < d \le d_0\), \(0 < T \le A d\), \(L \ge L_0(v, A, d, T)\), and \(d L^3 / 2 \le N \le 2 d L^3\), one has \(\Prob_N(W = w) \le C B^{-3/2} \ee^{-\norm{w}^2 / (8 B)}\) for all \(w \in \Z^3\), with matching lower bound \(c B^{-3/2} \ee^{-C' r^2 / B}\) for \(\max_i \abs{w_i} \le r \le a_0 B\) (and \(c B^{-3/2}\) on \(\norm{w}^2 \le h B\), as well as linear-scale lower bounds for \(\max_i \abs{w_i} \le a_1 X\)), together with the joint winding-cycle bound \(\Prob_N(\ell_{\mathrm{tag}} \ge u_0 N,\ \max_i \abs{W_i} > r_0 \sqrt{B}) \ge u_0 / 2\).
    \item \emph{Rare and accessible winding sectors:} for each fixed integer \(r \ge 1\), there exist positive constants \(d_0, u, y, a_0, a_1, a_2, C > 0\) (depending on \(v, A, r\)) such that for \(0 < d \le d_0\), \(0 < T \le A d\), \(L \ge L_0(v, A, r, d, T)\), and \(d L^3 / 2 \le N \le 2 d L^3\), conditional macroscopic tagged/pair cycles (parameter \(u\)) and the conditional \(r\)-cycle bound
    \begin{equation}\label{eq:sector-ranks-cond}
      \Prob_N\bigl(\exists r \text{ distinct cycles of length } \ge y N \mid W \in E\bigr) \ge y
    \end{equation}
    hold uniformly on every winding set \(E\) of mass \(\ge 2 \exp(-C X^{23/22})\) (including every single point \(\max_i \abs{w_i} \le a_1 X\) and every set \(E\) meeting \(\max_i \abs{w_i} \le a_0 B\), which automatically has positive mass; conditional macroscopic tagged/pair cycles also hold at every \(\norm{w}^2 \le a_2 X \log X\)).
    \item \emph{Cycle speed and Galilean-boosted sectors:} at any fixed \(\rho, T, A' > 0\) (without restricting to the cold regime), there exist \(q > 0\) and \(K \ge 1\) such that for all \(L \ge K\) and \(1 \le N \le 2\rho L^3\), \(\Prob_N(\mathcal{R}_{L, q, 0}) \le \ee^{-A' L}\). In the cold regime, there exists \(d_0 > 0\) such that for every \(0 < d \le d_0\) and \(0 < T \le A d\) there exists \(q > 0\) such that for every \(\varepsilon > 0\) there exist \(a' > 0\) and \(K \ge 1\) yielding, for all \(L \ge K\) and \(d L^3/2 \le N \le 2 d L^3\), with probability \(\ge 1 - \varepsilon\) that every cycle with \(W_C \neq 0\) has length \(\ge L / q\) and the total number of particles on winding cycles exceeds \(a' L \sqrt{B} / q\). Finally, for each fixed integer \(r \ge 1\), there exist \(d_0, u, y, a_0 > 0\) such that for every \(0 < d \le d_0\), \(0 < T \le A d\), and \(H > 0\), there exist \(q > 0\) and \(K \ge 1\) with \(q < K\) such that for all \(L \ge K\), \(d L^3/2 \le N \le 2 d L^3\), every \(w \in \Z^3\) with \(\max_i \abs{w_i} \le a_0 B\), and every shift \(b \in \Z^3\), setting \(t = w + N b\) and \(P = \Prob_N(W = t)\): \(P > 0\), conditional macroscopic cycles (parameter \(u\)) and~\eqref{eq:sector-ranks-cond} hold for \(E = \{t\}\), the joint speed-deviation probability obeys \(\Prob_N(W = t \text{ and } \mathcal{R}_{L,q,b}) \le \ee^{-H L} P\), and whenever \(b \neq 0\) the joint event that \(W = t\), \(r\) distinct cycles of length \(\ge y N\) exist, and every cycle satisfies \(W_C \neq 0\) has probability at least \((y - \ee^{-H L}) P\).
  \end{itemize}
\end{enumerate}
\end{theorem}

\subsection{High-density dilated non-radial families}\label{subsec:sim-dilated}

The same cubical-current architecture also applies to a complementary high-density weak-coupling family \(v_\rho(x) = (g / \rho) w(x)\) held fixed during \(L \to \infty\), including an explicit non-radial clipped-ball potential
\begin{equation}\label{eq:clipped}
  w_{\mathrm{clip}}(x) = \ind_{\norm{x} \le 1,\ \abs{x_1} \le 9/10},
  \qquad
  v_{\mathrm{clip}, \rho}(x) = \rho^{-1} w_{\mathrm{clip}}(x),
\end{equation}
which directly demonstrates that rotational symmetry is unnecessary.

\begin{theorem}[High-density dilated interactions and explicit non-radial example]\label{thm:dilated}
\leavevmode
\begin{enumerate}
  \item \emph{Unit-range profiles with support near the origin.} Let \(w : \R^3 \to [0, 1]\) be measurable, even, supported in \(\norm{x} \le 1\). For every \(\Theta > 0\), there exists a radius \(r(\Theta) > 0\), independent of \(w\), such that whenever \(\{x : \norm{x} < r(\Theta),\ w(x) > 0\}\) has positive Lebesgue measure (in particular, whenever \(\{w > 0\}\) has positive measure in every ball around the origin), at \(v_\rho = \rho^{-1} w\) and sufficiently large \(\rho \ge \rho_0\), for all \(0 < T \le \Theta\) and all \(L \ge L_0(w, \Theta, \rho, T)\) with \(\rho L^3 / 2 \le N \le 2\rho L^3\) one has simultaneous directional stiffness, fundamental-cube quadratic twist rigidity, pointwise ODLRO \(\gamma(x, y) \ge d_1 \rho\), macroscopic BEC \(n_0 \ge (d_1/2) N\), and macroscopic cycles. In particular, \(w_{\mathrm{clip}}\) in~\eqref{eq:clipped} is strictly non-radial and enjoys all of these simultaneous bounds for every \(\Theta > 0\).
  \item \emph{Arbitrary bounded even finite-range profiles and two-phase separation.} For any repulsive \(w\) with \(I(w) > 0\) (which may vanish identically in a neighborhood of the origin), there exist \(\Theta, \delta > 0\) such that for every \(0 < g \le \delta\) and \(\varepsilon > 0\), there exist \(\rho_0 \ge 1\) and positive constants \(C, h, c, u > 0\) (depending on \(w, g\)) such that for all \(\rho \ge \rho_0\) and \(v_\rho = (g/\rho) w\): (i) throughout \(0 < T \le \Theta\), for all \(L \ge L_0(w, g, \rho, T)\) and \(\rho L^3 / 2 \le N \le 2\rho L^3\), the unconditional canonical ensemble satisfies simultaneous order bounds, fundamental-cube twist rigidity, and Gaussian winding bounds, while conditional macroscopic tagged and pair cycles (parameter \(u\)) hold both on every winding set \(E\) with \(\Prob_N(W \in E) \ge C / L^3\) and at every central vector \(w_0 \in \Z^3\) with \(\norm{w_0}^2 \le h \rho L / T\) (where \(\Prob_N(W = w_0) \ge c (\rho L / T)^{-3/2}\)); and (ii) throughout \(T \ge (1 + \varepsilon)\Tid(\rho)\) (with \(L \sqrt{T} \ge 1\) and \(N \le (1 + \varepsilon)\rho L^3\)), full exponential normal-phase decay (Theorem~\ref{thm:normal-3d}) holds.
\end{enumerate}
\end{theorem}

\subsection{Proof mechanisms across regimes}\label{subsec:sim-proof}

Four core ideas drive Theorems~\ref{thm:thermal-simultaneous}--\ref{thm:dilated}:

\paragraph{Spatial-thermal dilation and non-radial spreading.}
For a general potential \(w\) with \(I(w) > 0\) that may vanish near the origin, local single-particle translations inside short imaginary-time slabs spread mass across the support of \(w\) without invoking rotational symmetry. For a fixed potential \(v\) in the cold regime \(0 < T \le A d\), rescaling coordinates by \(b = \sqrt{I d}\) maps \(L \mapsto X = L \sqrt{I d}\), \(d \mapsto \rho' = d / b^3\), \(T \mapsto T' = T / b^2 \le A / I\), and \(v'(x') = b^{-2} v(x'/b)\) with \(\int v' = 1 / \rho'\). Separating endpoints of distinct bridges by more than twice the rescaled range replaces the three-dimensional \(t^{-3/2}\) contact singularity by an integrable \(t^{-1/2}\) kernel bounded by a geometric constant times \(\int v'\), reducing the cold dilute gas to the high-density cubical-current theory.

\paragraph{Intersecting cubical currents and directed wiring graphs.}
In three dimensions, planar duality is unavailable; instead, we construct intersecting families of integer currents on coordinate planes of a cubical lattice and deduce arbitrary directional twist bounds by selecting a coordinate axis with maximal component of the rescaled twist vector. Resampling binary or multi-group endpoint matchings along short confined segments via positive integral decompositions expresses the grid twist phase through integer lattice currents; under a short-increment condition, sending the time mesh to zero identifies this grid phase with the continuum winding projection \(z \cdot W\) with vanishing discrepancy. On the resulting directed wiring graphs with high edge multiplicity, simultaneous avoidance bounds and two-hole cubic-block averages guarantee a macroscopic connected component of physical permutation orbits.

\paragraph{Marked-pair diagonal removal and cut-endpoint condensation.}
In the thermal regime \(b d \le T\), \(T^{3/2} \le \vartheta d\), Proposition~\ref{prop:thermal-chem-local}(3) supplies confined segments with \(b_s\)-separated endpoints. Marking labels independently with probability \(\alpha = J \sqrt{d}\) yields a lower bound on marked same-cycle pairs whose expectation given \(\pi\) is \(N \alpha + \alpha^2 \sum_C \abs{C}(\abs{C} - 1)\); subtracting the diagonal \(N \alpha\) in large boxes removes the \(\sqrt{d}\) degradation and produces the density-uniform cycle lower bound~\eqref{eq:thermal-cycles}. Opening a single segment endpoint, integrating its position over \(Q\), and summing over the marked label recovers \(L^3 n_0 Z_N(0)\), while controlling the volume excluded by nearby bridges yields \(n_0 \ge b_0 N\).

\paragraph{Contact-fee screening for uniform stiffness.}
With a single group of paths per site in the thermal regime \(T \ge B d\), the stiffness coefficient scales as \(T / \sqrt{d}\) (which vanishes as \(d \downarrow 0\) when \(T \ll \sqrt{d}\)). To obtain a density- and temperature-uniform stiffness coefficient \(a > 0\), we take \(f = \lfloor \kappa \sqrt{d} / T \rfloor\) groups of paths per site, marking with probability \(\alpha = J f \sqrt{d}\). For each confined row we sum heat-kernel contact bounds against nearby endpoints of other rows and reject rows whose contact fee exceeds \(\varepsilon\). Splitting the contact sum at length \(\mu / \sqrt{d}\) bounds the rejected-to-retained mass ratio by \(\xi(\mu, \kappa)\) uniformly in \(f \le \kappa \sqrt{d} / T\). Resampling interiors of one rejected candidate at each of \(m\) specified sites inside the confinement ball bounds the joint probability of a screening shortage across \(m\) sites by \((2 \xi D / c)^m\) without independence assumptions, closing the matching comparison with \(f\) groups and yielding a coefficient bounded below by \(\kappa / (23040 A \pi^2) > 0\).

\section{Feynman Exchange Cycles and Poisson--Dirichlet Statistics}\label{sec:cycles}

We now turn to the statistical behavior of physical permutation cycles across the phase diagram of the three-dimensional continuum Bose gas: exponential suppression in the normal phase, exact limiting cycle profiles at fixed thermal density, uniform all-temperature upper envelopes controlled by the ideal excess fraction, and exact convergence to Ewens\((1)\) and Poisson--Dirichlet \(\PD(1)\) laws (including asymptotic independence from total winding and pointwise conditioning at every central winding vector).

\subsection{Uniform normal phase and fixed-thermal-density limits}\label{subsec:cycles-normal}

For any repulsive \(v\) (explicitly permitting the ideal gas \(I = 0\)) and parameters \(\rho, T, R > 0\), define the insertion parameter
\begin{equation}\label{eq:insertion-cost}
  \mathrm{IC}(v, \rho, T, R) = (4\pi / T)^{3/2}\, R \rho \exp\!\left(\frac{R \rho I}{T}\right).
\end{equation}
Whenever \(\mathrm{IC}(v, \rho, T, R) < 1\), a direct Mayer-type cycle-insertion comparison yields exponential decay of \(f_s\) in \(L\) and \(\gamma\) in \(\norm{z}_{\mathbb{T}_L}\) for all \(L \ge 1\) and \(N = n + 1 \le R \rho L^3\). More strongly, above any fixed multiple \((1 + \varepsilon)\Tid(\rho)\) of the ideal transition temperature, complete exponential normal-phase behavior holds uniformly across all repulsive potentials with small dimensionless coupling \(\rho I^3\).

\begin{theorem}[Uniform normal phase and fixed-thermal-density cycle statistics]\label{thm:normal-3d}
\leavevmode
\begin{enumerate}
  \item \emph{Uniform normal phase above \((1 + \varepsilon)\Tid(\rho)\).} Fix \(\varepsilon > 0\). There exist positive constants \(\delta, C, c, B, b > 0\) and a positive sequence \((D_k)_{k \in \Nat}\) such that for \emph{every} repulsive \(v\) (including \(I = 0\)), every \(\rho, T > 0\) satisfying \(\rho I^3 \le \delta\) and \(T \ge (1 + \varepsilon)\Tid(\rho)\), and every \(L > 0\), \(N = n + 1 \ge 1\) with \(L \sqrt{T} \ge 1\) and \(N \le (1 + \varepsilon)\rho L^3\), setting \(\hat{r} = N / L^3\), \(u = L\sqrt{T}\), \(\tau = \hat{r} / T^{3/2}\), \(p = 2 C \tau^2 u \ee^{-c u}\), and \(P_{\mathrm{nz}} = \Prob_N(W \neq 0)\):
  \begin{align}
    &0 \le f_s(z) \le C \tau \ee^{-c u} \norm{z}^2,
    \qquad
    P_{\mathrm{nz}} \le p,
    \qquad
    1 - \frac{\mathrm{Re}\,Z_N(\theta z)}{Z_N(0)} \le 2 P_{\mathrm{nz}},
    \label{eq:norm-stiff}\\
    &0 \le \gamma(x, x + z) \le C \hat{r} \ee^{-c \sqrt{T}\,\norm{z}_{\mathbb{T}_L}},
    \qquad
    0 \le M_k T^{k/2} \le D_k \tau \quad (\forall k \in \Nat),
    \label{eq:norm-corr}\\
    &\E_N\bigl[\ee^{b \ell_{\mathrm{tag}}}\bigr] \le B,
    \qquad
    b n P_2 \le B,
    \qquad
    d\,\ee^{b d}\,\Prob_N(\ell_{\max} \ge d) \le N B \quad (\forall d \in \Nat),
    \label{eq:norm-cycles}
  \end{align}
  where \(b n P_2 \le B\) gives \(P_2 \le B / (b n)\) for \(n \ge 1\) (with \(P_2 = 0\) at \(N = 1\)), and whenever \(p \le 1/4\), \(-\log(\mathrm{Re}\,Z_N(\theta z)/Z_N(0)) \le 4 p\). (In particular, for any fixed \(v\), exponential decay of \(f_s\), \(\gamma\), and cycle tails holds for all sufficiently small \(\rho < \delta(v, \varepsilon)\) above \((1 + \varepsilon)\Tid(\rho)\).)
  \item \emph{Fixed-thermal-density limit and exponential concentration.} Fix any \(x > 0\) (including the critical value \(x = x_c\)). There exists a unique \(z \in (0, 1]\) with \(z = 1 \iff x \ge x_c\) and \(\sum_{j=1}^\infty (4\pi j)^{-3/2} z^j = \min(x, x_c)\). For every \(\varepsilon > 0\) and every cutoff \(B \in \Nat\), there exist \(c_{\mathrm{conc}} > 0\), \(\delta > 0\), and \(K \ge 1\) such that for every repulsive \(v\) (including \(I = 0\)), \(T > 0\), \(L > 0\), and \(N = n + 1\) satisfying
  \begin{equation}\label{eq:thermal-density-limit}
    L\sqrt{T} \ge K,
    \qquad
    \frac{N}{L^3} I^3 \le \delta,
    \qquad
    \left\lvert \frac{N}{(L\sqrt{T})^3} - x \right\rvert \le \delta,
  \end{equation}
  one has \(\abs{Z_n/Z_{n+1} - z} \le \varepsilon\), \(\abs{\log(Z_n/Z_{n+1}) - \log z} \le \varepsilon\),
  \begin{equation}\label{eq:activity-profile}
    \sum_{j=1}^B \left\lvert \Prob_N(\ell_{\mathrm{tag}} = j) - \frac{(4\pi j)^{-3/2} z^j}{x} \right\rvert \le \varepsilon,
  \end{equation}
  and the empirical finite-length cycle proportions \(C_j(\pi)/N = N^{-1} \sum_{i=1}^N \ind_{\abs{O_\pi(i)} = j}\) concentrate exponentially:
  \begin{equation}\label{eq:cycle-concentration}
    \Prob_N\!\left(\sum_{j=1}^B \left\lvert \frac{C_j(\pi)}{N} - \frac{(4\pi j)^{-3/2} z^j}{x} \right\rvert \ge \varepsilon\right)
    \le \ee^{-c_{\mathrm{conc}} N}.
  \end{equation}
  Taking the limit~\eqref{eq:thermal-density-limit} first and \(B \to \infty\) second gives \(\Prob_N(\ell_{\mathrm{tag}} > B) \to 1 - \min(x, x_c) / x\).
  \item \emph{Uniform pressure comparison.} For any \(D > 0\) and \(\varepsilon > 0\), there exist \(\delta > 0\) and \(K \ge 1\) such that for any two repulsive potentials \(v, w\), \(L\sqrt{T} \ge K\), \(\sqrt{T}\, I(v) \le \delta\), \(\sqrt{T}\, I(w) \le \delta\), and \(m \le n \le D (L\sqrt{T})^3\), the log-partition difference \(G_j = \log Z_{v,j}(0) - \log Z_{w,j}(0)\) obeys \(\abs{G_n - G_m} \le \varepsilon(n - m)\).
\end{enumerate}
\end{theorem}

\subsection{All-temperature ideal excess-fraction upper envelopes}\label{subsec:cycles-envelopes}

Across \emph{all} positive temperatures \(T > 0\) simultaneously, the ideal excess density fraction computed at the actual particle density \(\hat{d} = N / L^3\),
\begin{equation}\label{eq:excess-r}
  r = \max\!\left(0,\, 1 - \frac{x_c (L\sqrt{T})^3}{N}\right)
    = \left(1 - \frac{x_c T^{3/2}}{\hat{d}}\right)_+,
\end{equation}
uniformly caps both the cycle-length functionals and the Bose--Einstein condensate fraction.

\begin{theorem}[All-temperature upper envelopes for cycles and condensation]\label{thm:envelopes}
\leavevmode
\begin{enumerate}
  \item \emph{Exact finite-volume exponential occupation source bound.} For every repulsive \(v\), \(L > 0\), \(T > 0\), \(s \ge 0\), and \(N = n + 1 \ge 1\), writing \(Z_{0, m}(0)\) for the ideal Bose gas (\(v \equiv 0\)) partition function,
  \begin{equation}\label{eq:occ-source}
    \ee^{s n_0}\, Z_{v, N}(0)
    \le \sum_{k=0}^N \ee^{s k}\, Z_{0, N - k}(0).
  \end{equation}
  \item \emph{All-temperature uniform envelopes.} Fix \(\varepsilon > 0\). There exist \(\delta > 0\) and \(K \ge 2\) such that for \emph{every} repulsive \(v\) (including \(I = 0\)), every \(L > 0\), every \(T > 0\), and every \(N = n + 1 \ge K\) satisfying \((N / L^3) I^3 \le \delta\), with \(r\) given by~\eqref{eq:excess-r}:
  \begin{align}
    &\frac{n_0}{N} \le r + \varepsilon,
    \qquad
    P_2 \le \frac{r^2}{2} + \varepsilon,
    \qquad
    \E_N\!\left[\left(\frac{\ell_{\mathrm{tag}}}{N} - z\right)_+\right] \le \frac{(r - z)_+^2}{2} + \varepsilon \quad (\forall z \ge 0),
    \label{eq:env-occ-pair}\\
    &\E_N\!\left[f\!\left(\frac{\ell_{\mathrm{tag}}}{N}\right)\right] \le \int_0^r f(t)\, dt + \varepsilon,
    \label{eq:env-convex}
  \end{align}
  for every nondecreasing \(1\)-Lipschitz function \(f : [0, 1] \to \R\) with \(f(0) = 0\) such that \(t \mapsto t f(t)\) is convex on \([0, 1]\). In particular, for each fixed integer \(k \ge 1\), there exist \(\delta_k > 0\) and \(K_k \ge 2\) yielding \(\E_N[(\ell_{\mathrm{tag}}/N)^k] \le r^{k+1}/(k + 1) + \varepsilon\).
  \item \emph{Cold-regime upper bounds.} In the wider limit \(T / D^2 \to 0\), \(D I \to 0\), \(D L \to \infty\) with \(D^3 L^3 / 2 \le N \le 2 D^3 L^3\) (and in particular at fixed \(v\) with \(0 < T \le A d\), small \(d\), and large \(d L^3\)), the same inequalities hold with \(r = 1\): \(P_2 \le 1/2 + \varepsilon\), \(\E_N[(\ell_{\mathrm{tag}}/N)^k] \le 1/(k + 1) + \varepsilon\), and \(\E_N[(\ell_{\mathrm{tag}}/N - z)_+] \le (1 - z)^2/2 + \varepsilon\).
\end{enumerate}
\end{theorem}

Note that~\eqref{eq:env-occ-pair} applies directly on the ideal critical line \(x_c T^{3/2} = \hat{d}\) (where \(r = 0\)), forcing both \(n_0 / N \to 0\) and \(P_2 \to 0\) as \(\hat{d} I^3 \to 0\) and \(N \to \infty\). This provides an unconditional finite-volume analogue of Leggett's upper bound on the condensate fraction of a weakly repulsive Bose gas at the ideal critical temperature~\cite{Leggett2001}, without assuming extensivity of density fluctuations.

The order of limits also distinguishes this occupation bound from Theorem~1 of Price~\cite{Price2026}. For hard spheres and fixed bounded, nonnegative, radial finite-range potentials, Price compares the probability laws obtained by deleting a particle in distant boxes and applies multiscale routing to bound the one-body density matrix from below, establishing mean-square convergence of the random zero-mode fraction to \(r\) when the thermodynamic upper limit at fixed \((\rho, T)\) is taken before the supremum over \(T > 0\) and \(\rho \downarrow 0\). Here \(n_0\) denotes the \emph{mean} occupation: the source bound~\eqref{eq:occ-source} delivers a one-sided envelope in the joint limit \(N \to \infty\), \(\hat{d} I^3 \to 0\) without assuming radial symmetry, while Theorem~\ref{thm:envelopes} simultaneously caps the cycle partition through \(P_2\) and the tagged cycle.

\subsection{Universal Ewens\((1)\) and Poisson--Dirichlet \(\PD(1)\) laws}\label{subsec:cycles-pd1}

Whenever a positive fraction of particles resides in short cycles, the choice of normalization for ranked cycle lengths is crucial. For Euclidean random permutations with cycle weight \(\theta > 0\) above the critical density in dimension \(D \ge 3\), Elboim and Peled~\cite[Theorem~1.3]{ElboimPeled2019} establish a \(\PD(\theta)\) limit upon normalizing by the excess particle number \((\rho - \rho_c)L^D\), which at \(\theta = 1\) with Gaussian jumps recovers the ideal-gas normalization~\cite{BetzUeltschi2011,KonigVogelZass2025}. Similarly, for random interchange on discrete tori in dimension \(D \ge 3\) at sufficiently large fixed times, Klippel~\cite[Theorems~1.3 and~1.4]{Klippel2026} obtains a \(\PD(1)\) limit in \(\ell^1\) after retaining cycles above a diverging sublinear cutoff and dividing by their combined length. In our cold dilute regime \(0 < T \le A d\), the ideal excess fraction approaches unity, so retaining all cycles and normalizing directly by \(N\) yields convergence in distribution on \(\ell^1\) alongside the Ewens\((1)\) partition limit for any fixed sample of particle labels.

\begin{theorem}[Universal Ewens\((1)\) and Poisson--Dirichlet laws]\label{thm:pd1}
Fix repulsive \(v\) with \(I > 0\) and \(A > 0\). For every \(\varepsilon > 0\) (and fixed sample size \(k \in \Nat\) in part~(3)), there exist \(d_0 > 0\) and \(K \ge 1\) such that for all \(0 < d \le d_0\), \(L > 0\), \(0 < T \le A d\), and \(N = n + 1\) satisfying \(L \sqrt{I d} \ge K\) and \(d L^3 / 2 \le N \le 2 d L^3\):
\begin{enumerate}
  \item \emph{Same-cycle pair limit:} \(\abs{P_2 - 1/2} \le \varepsilon\).
  \item \emph{Uniform tagged cycle length:} uniformly over all thresholds \(z \in [0, 1]\),
  \begin{equation}\label{eq:tag-uniform}
    \left\lvert \Prob_N\!\left(\frac{\ell_{\mathrm{tag}}}{N} > z\right) - (1 - z) \right\rvert \le \varepsilon.
  \end{equation}
  \item \emph{Ewens\((1)\) partition law for \(k\)-samples with replacement:} for every test \(F\) on equivalence relations on \(\{1, \dots, k\}\) taking values in \([0, 1]\), drawing \(s_1, \dots, s_k\) independently and uniformly from \(\{1, \dots, N\}\),
  \begin{equation}\label{eq:ewens}
    \left\lvert \E_N\!\left[\frac{1}{N^k} \sum_{s : \{1,\dots,k\} \to \{1,\dots,N\}} F\bigl(\sim_{\pi, s}\bigr)\right]
      - \frac{1}{k!} \sum_{\sigma \in S_k} F\bigl(\sim_\sigma\bigr) \right\rvert \le \varepsilon,
  \end{equation}
  where \(a \sim_{\pi, s} b\) means that \(s(a)\) and \(s(b)\) lie in the same cycle of \(\pi\).
  \item \emph{Full ranked convergence to \(\PD(1)\):} the stick-breaking masses satisfy \(\sum_{j=1}^\infty P_j^\downarrow = 1\) almost surely, and for every bounded \(1\)-Lipschitz functional \(F : \R^\Nat \to [0, 1]\) (satisfying \(\abs{F(x) - F(y)} \le \sum_{j=1}^\infty \abs{x_j - y_j}\) whenever the \(\ell^1\) sum converges),
  \begin{equation}\label{eq:pd1}
    \left\lvert \E_N\bigl[F(X^\downarrow(\pi))\bigr] - \E\bigl[F(P^\downarrow)\bigr] \right\rvert \le \varepsilon.
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Asymptotic winding independence and central-winding conditioning}\label{subsec:cycles-winding}

Recall that \(W_C = \sum_{i \in C} u_i\) denotes the winding of an individual cycle \(C\); a macroscopic cycle can wind even when the net winding \(W = \sum_C W_C\) vanishes. In the supercritical periodic three-dimensional ideal gas, Sun~\cite[Corollary~4.2]{Sun2026} establishes a joint scaling limit for the leading cycle lengths and their individual windings: conditional on the limiting lengths per unit volume \(x_i\) of any fixed number of leading cycles, the rescaled windings \(W_{C_i} / \sqrt{L}\) converge to independent centered Gaussians with covariances \(2\beta x_i\,\mathrm{Id}_3\), so each cycle's individual winding retains information about its length.

Here we ask what the \emph{total} winding \(W = \sum_C W_C\) reveals about the ranked cycle lengths in the interacting gas. Local exchanges that split or merge cycles can preserve \(W\), as explored numerically in lattice spatial permutations~\cite{GrosskinskyLovisoloUeltschi2012}; we build such exchanges directly in the continuum to control both the joint law and the law weighted by squared directional winding, while conditioning on an exact individual sector \(W = w\) (including \(w = 0\)) requires an additional estimate inside each central sector.

\begin{theorem}[Asymptotic winding independence and pointwise central conditioning]\label{thm:winding-indep}
Fix repulsive \(v\) with \(I > 0\) and \(A > 0\).
\begin{enumerate}
  \item \emph{Joint independence with total winding \(W\).} For every \(\varepsilon > 0\) there exist \(d_0 > 0\) and \(K \ge 1\) such that for \(0 < d \le d_0\), \(0 < T \le A d\), \(L\sqrt{I d} \ge K\), \(d L^3 / 2 \le N \le 2 d L^3\), and every \(F : \Z^3 \times \R^\Nat \to [0, 1]\) that is \(1\)-Lipschitz in the \(\ell^1\) metric on its second argument uniformly in \(w \in \Z^3\),
  \begin{equation}\label{eq:joint-ranks}
    \left\lvert \E_N\bigl[F(W, X^\downarrow(\pi))\bigr]
      - \E_N\!\left[\int F(W, P^\downarrow)\, d\PD(1)\right] \right\rvert \le \varepsilon.
  \end{equation}
  \item \emph{Stiffness-weighted cycle law.} Under the same hypotheses, for every unit direction \(z \in \R^3\) (\(\norm{z} = 1\)), \(f_s(z) > 0\) and for every \(F : \R^\Nat \to [0, 1]\) that is \(1\)-Lipschitz in \(\ell^1\),
  \begin{equation}\label{eq:response-cycles}
    \left\lvert \frac{\E_N\bigl[(z \cdot W)^2\, F(X^\downarrow(\pi))\bigr]}{\E_N\bigl[(z \cdot W)^2\bigr]}
      - \E\bigl[F(P^\downarrow)\bigr] \right\rvert \le \varepsilon.
  \end{equation}
  \item \emph{Pointwise conditional limits at central windings including \(W = 0\).} Fix any \(H > 0\) and \(\varepsilon > 0\). There exists \(d_0 > 0\) such that for every \(0 < d \le d_0\) and \(0 < T \le A d\), there exists \(L_0 = L_0(v, A, H, \varepsilon, d, T) \ge 1\) such that for all \(L \ge L_0\), all \(d L^3 / 2 \le N = n + 1 \le 2 d L^3\), and every individual winding vector \(w \in \Z^3\) satisfying \(\max_i \abs{w_i} \le H \sqrt{d L / T}\) (including \(w = 0\)), one has \(\Prob_N(W = w) > 0\),
  \begin{equation}\label{eq:pinned-pair}
    \left\lvert \frac{\E_N\bigl[\frac{\sum_C \abs{C}(\abs{C}-1)}{N(N-1)};\, W = w\bigr]}{\Prob_N(W = w)} - \frac{1}{2} \right\rvert \le \varepsilon,
  \end{equation}
  and for every \(1\)-Lipschitz functional \(F : \R^\Nat \to [0, 1]\) in \(\ell^1\),
  \begin{equation}\label{eq:pinned-ranks}
    \left\lvert \frac{\E_N\bigl[F(X^\downarrow(\pi));\, W = w\bigr]}{\Prob_N(W = w)}
      - \E\bigl[F(P^\downarrow)\bigr] \right\rvert \le \varepsilon.
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Key steps in the cycle-statistics proofs}\label{subsec:cycles-proof}

\paragraph{Midpoint transposition toggling and all-temperature envelopes.}
To prove \(P_2 \le 1/2 + o(1)\) and~\eqref{eq:env-convex}, partition the midpoint region at a short imaginary time \(t\) into \(J\) cells of diameter at most \(\lambda \sqrt{t}\). Inside each cell, exchange two coordinates one at a time via an auxiliary midpoint: dropping only the moving particle's repulsion and broadening its free heat kernel incurs at most a factor \((1 + \lambda)^{3/2} \ee^{\lambda / 4}\) per kernel, while a one-sided trace inequality and repeated squaring bound the residual integral. Crucially, composing \(\pi\) with a transposition of two distinct labels toggles whether they lie on a common cycle, separating the diagonal self-pair term (controlled via \(J\)) and forcing \(P_2 \le 1/2 + o(1)\). Combining this upper mechanism with the uniform pressure comparison (Theorem~\ref{thm:normal-3d}(3)) against the ideal gas produces the all-temperature cycle envelopes~\eqref{eq:env-occ-pair}--\eqref{eq:env-convex}, while inserting an exponential source for the zero-momentum orbital and dropping repulsive pair terms gives the exact inequality~\eqref{eq:occ-source} and hence \(n_0 / N \le r + \varepsilon\).

\paragraph{Positive-semidefinite routing comparison and finite-sample lifting.}
For the matching lower bound in Theorem~\ref{thm:pd1}, observe that the cycle-membership matrix \(M_{ij}(\pi) = \ind_{i \sim_\pi j}\) is positive semidefinite for every \(\pi \in S_N\), because \(\sum_{i,j} w_i w_j M_{ij}(\pi) = \sum_C (\sum_{i \in C} w_i)^2 \ge 0\). On the directed wiring graph built from marked grids in the cold dilute regime, this quadratic form compares global pair counts with local vertex exchanges; retaining one-row and two-row terms in the positive expansion and controlling missing rows yields \(\E_N[\sum_C \abs{C}^2] \ge (1/2 - 11\delta) N^2\), proving \(P_2 \to 1/2\). Because the gap between local and global pair counts measures a sum of squared deviations of cycle frequencies across spatial cells, its vanishing implies that local first-return sampling matches global uniform sampling with replacement, establishing~\eqref{eq:tag-uniform} and the Ewens\((1)\) total-variation limit~\eqref{eq:ewens}. Approximating the full ranked vector \(X^\downarrow(\pi)\) in \(\ell^1\) from a large finite sample \(k\) then yields~\eqref{eq:pd1}.

\paragraph{Winding-preserving local exchanges.}
To decouple cycle lengths from total winding \(W\) in Theorem~\ref{thm:winding-indep}, we lift the midpoint exchanges to the universal covering space so that every local swap preserves the exact sum \(W = \sum_i u_i\) of integer lifts, yielding the joint comparison~\eqref{eq:joint-ranks}. To deduce the stiffness-weighted limit~\eqref{eq:response-cycles} for a unit vector \(z\), we truncate the normalized squared winding projection \(X = (L^2 T / (2 N))(z \cdot W)^2\) at height \(M\); a fourth-moment estimate bounds the discarded tail by \(12\ee / M\), and applying~\eqref{eq:joint-ranks} to the clipped test and dividing by the uniform positive stiffness lower bound \(f_s(z) \ge a / 2\) yields~\eqref{eq:response-cycles}. Finally, conditioning on an individual central winding vector \(w\) with \(\max_i \abs{w_i} \le H\sqrt{d L / T}\) and controlling cell-mark shortages inside the fixed-\(w\) sector establishes the pointwise relative bounds~\eqref{eq:pinned-pair}--\eqref{eq:pinned-ranks} without requiring any lower-bound hypothesis on \(\Prob_N(W = w)\).

\section{Planar BKT Order in the High-Density Unit-Disk Gas}\label{sec:planar}

In the planar canonical Bose gas, positive superfluid stiffness can coexist with the absence of macroscopic occupation of any single orbital~\cite{Hohenberg1967,Berezinskii1972,KosterlitzThouless1973}, and the density regime governs the quantitative structure of the phase diagram. In the dilute limit \(\rho \downarrow 0\) with a fixed nonnegative, radial finite-range repulsion of positive scattering length (including hard disks), Goel~\cite[Theorem~1.1]{Goel2D2026} obtains positive stiffness and two-sided power-law bounds at each fixed \(0 < T \le \rho / (\ell \log\ell)\) (where \(\ell = \log(1/\rho)\)) together with exponential decay of stiffness and correlations for \(T \ge 4\pi\rho / (\log\ell - \log\log\ell - C_*)\).

Here we treat the complementary high-density weak-coupling unit-disk gas \(v_\rho(r) = \rho^{-1}\ind_{r \le 1}\) on \(Q = [0, L)^2\), held fixed as \(L \to \infty\). Adapting Goel's multiscale correction of integer errors in phase differences, the growing multiplicity of local path choices at large \(\rho\) yields a uniform stiffness lower bound and a single common box threshold \(L_0(\Theta)\) throughout \(0 < T \le \Theta\) for any prescribed \(\Theta > 0\) once \(\rho\) is sufficiently large.

\subsection{Phase definitions and low-temperature BKT order}\label{subsec:planar-low}

For a radial potential \(v\) and parameters \(\rho, T > 0\), we say \((\rho, T)\) lies in the \emph{superfluid BKT phase} if there exist \(a, c, C, \mu, \nu, \delta, L_0 > 0\) such that for all \(L \ge L_0\) and \(N = n + 1\) with \(\abs{N / L^2 - \rho} \le \delta\): \(\mathrm{Re}\,Z_N(0) > 0\), \(f_s \ge a\), and for all \(x, z \in \R^2\), \(\mathrm{Im}\,\gamma(x, x+z) = 0\) and
\begin{equation}\label{eq:2d-sf-def}
  c (1 + \norm{z}_{\mathbb{T}_L})^{-\mu}
  \le \gamma(x, x + z)
  \le C (1 + \norm{z}_{\mathbb{T}_L})^{-\nu}.
\end{equation}
We say \((\rho, T)\) lies in the \emph{normal phase} if there exist \(C, c, \delta, L_0 > 0\) such that for all \(L \ge L_0\) and \(\abs{N / L^2 - \rho} \le \delta\): \(\mathrm{Re}\,Z_N(0) > 0\), \(0 \le f_s \le C \ee^{-c L}\), and \(0 \le \gamma(x, x+z) \le C \ee^{-c \norm{z}_{\mathbb{T}_L}}\) (with \(\mathrm{Im}\,\gamma = 0\)). Define the extended-real phase endpoints
\begin{align}
  T_-(\rho) &= \sup\bigl\{s > 0 : (\rho, T) \text{ is in the superfluid BKT phase for all } 0 < T < s\bigr\},
  \label{eq:2d-Tminus}\\
  T_+(\rho) &= \inf\bigl\{s > 0 : (\rho, T) \text{ is in the normal phase for all } T > s\bigr\}.
  \label{eq:2d-Tplus}
\end{align}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.70,5.95);

  \fill[hotfill]
    plot[domain=0.2105:1.00,samples=50] ({1.10 + 7.60*\x}, {2.95 + 2.35*pow(\x - 0.14, 0.85)})
    -- (8.70,5.95) -- (2.70,5.95) -- cycle;

  \fill[coldfill]
    (4.45,0.95) rectangle (8.70,2.38);

  \draw[hotink!70,densely dotted,line width=0.75pt] (2.70,0.95) -- (2.70,5.95);
  \draw[coldink!80,densely dotted,line width=0.75pt] (4.45,0.95) -- (4.45,2.38);

  \draw[hotink,line width=1.3pt]
    plot[domain=0.2105:1.00,samples=50] ({1.10 + 7.60*\x}, {2.95 + 2.35*pow(\x - 0.14, 0.85)});

  \draw[coldink,line width=1.35pt] (4.45,2.38) -- (8.70,2.38);

  \draw[deepblue,densely dashed,line width=0.95pt]
    plot[domain=0.4408:1.00,samples=35] ({1.10 + 7.60*\x}, {2.78 + 0.72*pow(\x - 0.44, 0.90)});
  \draw[accentred,dash dot,line width=0.95pt]
    plot[domain=0.4408:1.00,samples=35] ({1.10 + 7.60*\x}, {3.28 + 0.98*pow(\x - 0.44, 0.90)});

  \fill[hotink] (2.70,3.20) circle (1.8pt);
  \fill[coldink] (4.45,2.38) circle (1.8pt);

  \node[anchor=west,font=\fontsize{6.8pt}{8.0pt}\selectfont\bfseries,text=hotink,align=left] at (3.10,5.32)
    {Normal phase\\[-1pt]\(f_s \le C\ee^{-cL},\ \gamma \le C\ee^{-cR}\)};

  \node[anchor=west,font=\fontsize{6.5pt}{7.8pt}\selectfont\bfseries,text=coldink,align=left] at (4.62,1.66)
    {BKT superfluid phase\\[-1pt]\(f_s \ge a\), power-law \(\gamma\) bounds};

  \node[anchor=west,font=\fontsize{6.4pt}{7.5pt}\selectfont,text=subgray,align=left] at (1.24,1.72)
    {All \(T > 0\):\\[-1pt]no BEC\\[-1pt]\(\le D L^{2-\alpha}\)};

  \node[anchor=south east,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=hotink] at (8.55,5.18)
    {\(H(\rho)\)};
  \node[anchor=south east,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=accentred] at (8.55,4.08)
    {\(T_+(\rho)\)};
  \node[anchor=north east,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=deepblue] at (8.55,3.16)
    {\(T_-(\rho)\)};
  \node[anchor=south east,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=coldink] at (8.55,2.42)
    {\(T = \Theta\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.20,5.84) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.70,5.95);

\foreach \tx in {1.10, 2.70, 4.45, 6.58, 8.70} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.95) -- (\tx,5.82);
}
\foreach \tx in {1.90, 3.58, 5.51, 7.64} {
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.95) -- (\tx,5.88);
}
\node[below=2pt,font=\scriptsize] at (1.10,0.95) {\(1\)};
\node[below=2pt,font=\scriptsize,text=hotink] at (2.70,0.95) {\(\ee^{32}\)};
\node[below=2pt,font=\scriptsize,text=coldink] at (4.45,0.95) {\(\rho_0(\Theta)\)};
\node[font=\footnotesize] at (4.90,0.20) {Target density \(\rho\) (unit-disk potential \(v_\rho = \rho^{-1}\ind_{r\le 1}\), schematic)};

\foreach \ty in {0.95, 2.38, 4.16, 5.95} {
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.6pt] (8.70,\ty) -- (8.57,\ty);
}
\foreach \ty in {1.66, 3.27, 5.05} {
  \draw[black,line width=0.45pt] (1.10,\ty) -- (1.17,\ty);
  \draw[black,line width=0.45pt] (8.70,\ty) -- (8.63,\ty);
}
\node[left=2pt,font=\scriptsize] at (1.10,0.95) {\(0\)};
\node[left=2pt,font=\scriptsize,text=coldink] at (1.10,2.38) {\(\Theta\)};
\node[rotate=90,font=\footnotesize] at (0.46,3.45) {Temperature \(T\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (9.02,5.96) {(b)};

\begin{scope}[shift={(9.85,3.55)}]
  \fill[coldfill!55] (0,0) rectangle (3.85,1.88);
  \draw[coldink!75,densely dashed,line width=0.65pt] (0,0) rectangle (3.85,1.88);

  \draw[coldink,line width=1.35pt]
    (0,1.34) .. controls (0.92,1.68) and (1.58,0.96) .. (2.35,1.32)
    .. controls (3.00,1.62) and (3.42,1.22) .. (3.85,1.34);
  \draw[coldink,->,line width=0.95pt] (1.72,1.18) -- (2.04,1.22);
  \fill[coldink] (0,1.34) circle (1.7pt);
  \fill[coldink] (3.85,1.34) circle (1.7pt);

  \draw[deepblue,densely dashed,line width=1.0pt]
    (0.62,0.48) .. controls (1.42,0.82) and (2.42,0.22) .. (3.22,0.58);
  \fill[deepblue] (0.62,0.48) circle (2.0pt);
  \draw[deepblue,fill=white,line width=0.9pt] (3.22,0.58) circle (2.0pt);
  \node[font=\fontsize{6.4pt}{7.4pt}\selectfont,text=deepblue,anchor=east] at (0.55,0.48) {\(x\)};
  \node[font=\fontsize{6.4pt}{7.4pt}\selectfont,text=deepblue,anchor=west] at (3.29,0.58) {\(y\)};

  \node[font=\fontsize{6.6pt}{7.6pt}\selectfont,text=coldink] at (1.92,-0.28)
    {BKT: winding cycle \(> \varepsilon L\), power-law \(\gamma\)};
\end{scope}

\begin{scope}[shift={(9.85,0.95)}]
  \draw[subgray!65,densely dashed,line width=0.65pt] (0,0) rectangle (3.85,1.88);

  \draw[hotink,line width=0.95pt]
    (0.75,1.22) .. controls (1.02,1.52) and (1.28,1.25) .. (1.05,0.98)
    .. controls (0.85,0.82) and (0.55,0.98) .. (0.75,1.22);
  \draw[hotink,line width=0.95pt]
    (2.35,1.35) .. controls (2.68,1.62) and (2.95,1.30) .. (2.65,1.08)
    .. controls (2.42,0.95) and (2.18,1.12) .. (2.35,1.35);
  \draw[hotink,line width=0.95pt]
    (1.55,0.52) .. controls (1.82,0.78) and (2.08,0.52) .. (1.82,0.30)
    .. controls (1.58,0.18) and (1.35,0.34) .. (1.55,0.52);
  \draw[hotink,line width=0.95pt]
    (3.02,0.58) .. controls (3.32,0.80) and (3.52,0.52) .. (3.25,0.32)
    .. controls (3.02,0.22) and (2.82,0.40) .. (3.02,0.58);

  \node[font=\fontsize{6.6pt}{7.6pt}\selectfont,text=hotink] at (1.92,-0.28)
    {Normal: short loops, \(\E[\ee^{c\ell_{\mathrm{tag}}}] \le C\)};
\end{scope}
\end{tikzpicture}
\caption{(a)~Schematic \((\rho, T)\) phase diagram of the two-dimensional canonical Bose gas with fixed high-density unit-disk repulsion \(v_\rho(r) = \rho^{-1}\ind_{r \le 1}\) held constant during \(L \to \infty\) (with \(R = \norm{x - y}_{\mathbb{T}_L}\)). For any temperature ceiling \(\Theta > 0\) and \(\rho \ge \rho_0(\Theta)\), the low-temperature BKT superfluid phase holds on \(0 < T \le \Theta\) with a common box threshold \(L_0(\Theta)\) (light blue, Theorem~\ref{thm:2d-bkt}). For \(\rho \ge \ee^{32}\), the exponential normal phase holds above the explicit sufficient threshold \(H(\rho) = 4\pi\rho/(\log\rho - \log\log\rho + \log 4)\) (light red, Theorem~\ref{thm:2d-normal}), ordering \(\Theta \le T_-(\rho) \le T_+(\rho) \le H(\rho)\) for all \(\rho \ge \max\{\rho_0(\Theta), \ee^{32}\}\); the dashed and dash-dot curves for \(T_\pm(\rho)\) in the unproved white window are illustrative (equality and monotonicity remain open). At every \(\rho \ge 1\) and \(T > 0\), every \(L^2\)-normalized measurable orbital has subextensive occupation \(\le D L^{2-\alpha}\) (Theorem~\ref{thm:2d-nobec}). (b)~Top: in the BKT phase, a winding cycle of length \(> \varepsilon L\) occurs with probability at least \(1 - C T/\rho\) alongside two-sided power-law one-body correlations. Bottom: in the normal phase, cycles remain short with finite exponential moments and exponentially decaying stiffness.}
\label{fig:phase2d}
\end{figure}

\begin{theorem}[Low-temperature planar BKT phase with uniform box threshold]\label{thm:2d-bkt}
Fix any temperature ceiling \(\Theta > 0\) (the quantifier below also holds vacuously for \(\Theta \le 0\)).
\begin{enumerate}
  \item \emph{Uniform box threshold for stiffness and correlations.} There exist positive constants \(\rho_0 \ge 1\) and \(L_0, d_1, a, W_0, C, \nu, h, y, c_w, U, K > 0\), depending only on \(\Theta\), such that for \emph{every} \(\rho \ge \rho_0\), every \(0 < T \le \Theta\), every \(L \ge L_0\), and every \(N = n + 1\) with \(\rho L^2 / 2 \le N \le 2\rho L^2\):
  \begin{align}
    &f_s \ge a,
    \qquad
    d_1 \rho (1 + \norm{z}_{\mathbb{T}_L})^{-W_0/\rho}
      \le \gamma(x, x + z)
      \le C \rho (1 + \norm{z}_{\mathbb{T}_L})^{-\nu T / \rho},
    \label{eq:2d-power}\\
    &\min\!\bigl(T \log(N^2),\, h \rho \norm{z}^2 \theta^2\bigr)
      \le F_N(\theta z) - F_N(0)
      \qquad (\max_{i=1,2} \abs{\theta z_i} \le \pi),
    \label{eq:2d-trunc-twist}
  \end{align}
  and every winding vector \(w \in \Z^2\) satisfies
  \begin{equation}\label{eq:2d-wind-upper}
    \Prob_N(W = w) \le U \frac{T}{\rho} \exp\!\left(-\frac{\norm{w}^2}{8 (\rho / T)}\right),
  \end{equation}
  while whenever \(\max_i \abs{w_i} \le s\) and either \(s \le y \rho / T\), \(N \le y \rho / T\), or \(\max_i \abs{(w - N u)_i} \le y \rho / T\) for some \(u \in \Z^2\),
  \begin{equation}\label{eq:2d-wind-lower}
    \Prob_N(W = w) \ge c_w \frac{T}{\rho} \exp\!\left(-\frac{K s^2}{\rho / T}\right).
  \end{equation}
  Allowing a box threshold \(L_0(\Theta, \rho, T)\) removes the truncation in~\eqref{eq:2d-trunc-twist}, giving full fundamental-square quadratic twist rigidity \(F_N(\theta z) - F_N(0) \ge a' \rho \norm{z}^2 \theta^2\), central lower bound \(c' T/\rho\) on \(\norm{w}^2 \le \delta \rho / T\), and linear-window lower bound~\eqref{eq:2d-wind-lower} for \(s \le a'' \rho / T\).
  \item \emph{Diverging correlation length and long winding cycles.} There exist \(a_0, b_0, c_0 > 0\) depending only on \(\Theta\) (with \(W_0 \le \rho_0\)) such that for \(\rho \ge \rho_0\), \(0 < T \le \Theta\), \(L \ge L_0(\Theta, \rho, T)\), and \(\rho L^2 / 2 \le N \le 2\rho L^2\),
  \begin{equation}\label{eq:2d-low-moments}
    M_0 \ge a_0 \rho L^{2 - W_0 / \rho},
    \qquad
    M_2 \ge b_0 \rho L^{4 - W_0 / \rho},
    \qquad
    \xi_2 \ge c_0 L^{1 - W_0 / (4\rho)}.
  \end{equation}
  In addition, there exists \(c_1 = c_1(\Theta, \rho, T) > 0\) such that for \(L \ge L_0(\Theta, \rho, T)\) and \(\rho L^2 / 2 \le N \le 2\rho L^2\),
  \begin{equation}\label{eq:2d-long-cycles}
    \E_N\bigl[\min(\ell_{\mathrm{tag}}, R)\bigr] \ge c_1 \sqrt{1 + \log R}
    \qquad (1 \le R \le L),
  \end{equation}
  and there exists \(\varepsilon = \varepsilon(\rho, T) > 0\) with \(1 - C_1 T / \rho \ge 1/2\) such that a cycle of length \(> \varepsilon L\) carrying nonzero winding occurs with probability at least \(1 - C_1 T / \rho\) (following from the all-temperature short-cycle detection bound \(\Prob_N(\exists \text{ winding cycle} > \varepsilon L) \ge 1 - \Prob_N(W = 0) - C_2 \ee^{-c_2 L}\), which holds for every fixed \(\rho \ge 1\), \(T > 0\) across all \(L \ge 1\) and \(N \le 2\rho L^2\)).
\end{enumerate}
\end{theorem}

\subsection{Sharpened normal threshold and ordered endpoints}\label{subsec:planar-normal}

\begin{theorem}[Logarithmic normal threshold and ordered BKT endpoints]\label{thm:2d-normal}
\leavevmode
\begin{enumerate}
  \item \emph{Explicit high-temperature criterion.} Whenever \(\rho, T, R > 0\) satisfy \((4\pi / T) R \rho \ee^{R\pi / T} < 1\), there exist \(C, c > 0\) such that for all \(L \ge 1\) and \(N = n + 1 \le R \rho L^2\), \(0 \le f_s \le C \ee^{-c L}\) and \(0 \le \gamma(x, x + z) \le C \ee^{-c \norm{z}_{\mathbb{T}_L}}\). Moreover, for \(\rho \ge 1\), every spatial moment \(M_k \le D_k\) (\(k \in \Nat\)) is uniformly bounded in \(L\), and at \(R = 2\) with \(\rho L^2/2 \le N \le 2\rho L^2\) both \(n_0 \in [b, D]\) and \(\xi_2 \le D\) stay uniformly bounded.
  \item \emph{Sharpened logarithmic threshold and diagnostics.} For every \(\rho \ge \ee^{10}\), the normal phase holds for all \(T \ge 4\pi \rho / (\log\rho - 2\log\log\rho - 4)\); moreover, for each such \((\rho, T)\) there exist \(R > 1\) and \(C > 0\) such that for all \(L \ge 1\) and \(\rho L^2 / 2 \le N \le R \rho L^2\), \(\E_N[\ee^{\ell_{\mathrm{tag}} / (2T)}] \le C\) and \(d\,\ee^{d/(2T)}\Prob_N(\ell_{\max} \ge d) \le N C\). For every \(\rho \ge \ee^{32}\), the normal phase holds for all
  \begin{equation}\label{eq:2d-corrected-H}
    T \ge H(\rho) := \frac{4\pi\rho}{\log\rho - \log\log\rho + \log 4},
  \end{equation}
  yielding \(T_+(\rho) \le H(\rho)\), together with a density ratio \(r > 1\) and constants \(c, C > 0\) such that for \(L \ge 1\) and \(\rho L^2 / 2 \le N \le r \rho L^2\) all spatial moments \(M_k\) are uniformly bounded in \(L\), \(\xi_2 \le C\), \(\E_N[\ee^{c \ell_{\mathrm{tag}}}] \le C\), and \(d\,\ee^{c d}\,\Prob_N(\ell_{\max} \ge d) \le N C\). In particular, \(\limsup_{\rho \to \infty} T_+(\rho) (\log\rho) / \rho \le 4\pi\).
  \item \emph{Ordered BKT transition endpoints.} For every \(\Theta > 0\), there exists \(\rho_0 \ge 1\) such that for all \(\rho \ge \rho_0\), the low-temperature BKT phase holds on \((0, \Theta]\), the normal phase holds on \([64\pi\rho, \infty)\) (and on \([H(\rho), \infty)\) once \(\rho \ge \ee^{32}\)), and
  \begin{equation}\label{eq:2d-endpoints}
    \Theta \le T_-(\rho) \le T_+(\rho) \le \min\bigl(64\pi\rho,\, H(\rho)\bigr)
    \qquad (\rho \ge \max(\rho_0, \ee^{32})).
  \end{equation}
\end{enumerate}
\end{theorem}

The explicit sufficient threshold \(H(\rho)\) in~\eqref{eq:2d-corrected-H} matches the asymptotic scaling \(4\pi\rho / \log\rho\) of the weak-coupling two-dimensional BKT transition scale \(T_c \approx 4\pi\rho / \log(\xi / g)\) predicted by Fisher and Hohenberg~\cite{FisherHohenberg1988} and Prokof'ev, Ruebenacker, and Svistunov~\cite{ProkofevRuebenackerSvistunov2001} (for dimensionless coupling \(g \sim \rho^{-1}\) in units \(\hbar^2 / (2m) = 1\)), providing a rigorous upper bound with the first logarithmic correction \(-\log\log\rho + \log 4\). It complements the dilute two-dimensional normal-phase upper bound of Seiringer and Ueltschi~\cite{SeiringerUeltschi2009} (which scales as \(4\pi\rho / \log\abs{\log(a^2\rho)}\) in the dilute regime \(a^2\rho \ll 1\)) in the high-density weak-coupling regime \(\rho \gg 1\), \(v_\rho = \rho^{-1}\ind_{r \le 1}\).

\subsection{All-temperature absence of condensation and lower floors}\label{subsec:planar-nobec}

Mullin, Holzmann, and Lalo\"e~\cite{MullinHolzmannLaloe2000} distinguish macroscopic occupation of a single orbital from occupation spread over a growing band of low-energy states in the Hohenberg argument. Because the bound~\eqref{eq:2d-nobec} below is uniform over all normalized Borel measurable orbitals, summing it over any \(m\) orthonormal orbitals bounds their combined occupation by \(m D L^{2-\alpha}\), which remains subextensive whenever \(m = o(L^\alpha)\).

\begin{theorem}[Uniform Hohenberg no-condensation and all-temperature floors]\label{thm:2d-nobec}
Fix any \(\rho \ge 1\) and any temperature \(T > 0\).
\begin{enumerate}
  \item \emph{Algebraic correlation decay and uniform absence of BEC.} There exist \(C, \nu, D, \alpha > 0\) and \(L_0 \ge 1\) such that for all \(L \ge L_0\) and all \(N = n + 1 \le 2\rho L^2\), one has \(\abs{\gamma(x, y)} \le C (1 + \norm{y - x}_{\mathbb{T}_L})^{-\nu}\) for all \(x, y \in \R^2\), and for \emph{every} measurable orbital \(\psi : \R^2 \to \C\) with \(\int_Q \abs{\psi}^2 = 1\) (which may vary arbitrarily with \(L\) and \(N\)),
  \begin{equation}\label{eq:2d-nobec}
    \int_Q \int_Q \abs{\overline{\psi(x)}\,\gamma(x, y)\,\psi(y)}\, dx\, dy \le D L^{2 - \alpha},
    \qquad
    \abs{\langle \psi, \gamma \psi \rangle} \le D L^{2 - \alpha}.
  \end{equation}
  In particular, the maximum orbital occupation fraction \(n_0 / N\) vanishes as \(L \to \infty\) throughout both the BKT and normal phases.
  \item \emph{All-temperature finite-volume lower floors.} At every fixed \(\rho \ge 1\) and \(T > 0\): (a) for \(L \ge 1\) and \(\rho L^2/2 \le N \le 2\rho L^2\), \(\gamma(x, y) \ge b\, G_L^{\mathrm{per}}(1/T, y - x)\) and \(n_0 \ge b > 0\); (b) for \(L \ge 6\) and \(\rho L^2 / 2 \le N \le 2\rho L^2\), \(\gamma(x, y) \ge c \ee^{-C \norm{y - x}_{\mathbb{T}_L}}\), \(\Prob_N(W_1 \neq 0) \ge c \ee^{-C L}\), and \(f_s \ge (L^2 T / (2N))\Prob_N(W_1 \neq 0) \ge c \ee^{-C L}\); and (c) there exist \(c', C' > 0\) (depending on \(\rho, T\)) such that for every \(L \ge 1\), \(\rho L^2/2 \le N \le 2\rho L^2\), and every cycle length \(1 \le k \le N\), two independent lower bounds hold:
  \begin{equation}\label{eq:2d-every-length}
    \Prob_N(\ell_{\mathrm{tag}} = k)
    \ge \max\!\left\{
      \frac{(4\pi k / T)^{-1}\,\exp\!\bigl(-(k^2 / \rho + 2\pi k)/T\bigr)}
           {2\rho\,\bigl((1 + 8(T + 1)/\rho)\,\ee\bigr)^k},\;
      c' \ee^{-C' k}
    \right\}.
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Outline of the planar proofs}\label{subsec:planar-proof}

In the low-temperature interval \(0 < T \le \Theta\), local particle-count estimates bound overcrowding and shortages in unit cells, yielding \(\Omega(\rho)\) binary routing choices per cell across short imaginary-time slabs. Applying the planar dependent-mask cost calculus and multiscale integer charge cancellation controls both open two-defect dipole tests and closed winding tests. Conditional winding variances add across time intervals, preserving the \(\beta = 1/T\) factor and giving \(f_s \ge a\) and truncated twist rigidity~\eqref{eq:2d-trunc-twist} (upgraded to full fundamental-square quadratic rigidity once \(L \ge L_0(\Theta, \rho, T)\)). Counting eligible labels at the cut compensates the marking probability and delivers the linear \(\rho\) prefactor together with \(1/\rho\)-scaled exponents in~\eqref{eq:2d-power} using a single box threshold \(L_0(\Theta)\) chosen before \((\rho, T)\).

For the sharpened normal bound~\eqref{eq:2d-corrected-H}, inserting closed cycles of length \(k\) produces an area-normalized lower bound \(T \exp[-(\pi R_0 k + k^2/\rho)/T]/(4\pi k)\) at density \(\le R_0 \rho\). Summing a finite range of lengths drives a recurrence controlling \(Z_{N-j}/Z_N\) exponentially in \(j\) while retaining the full physical permutation sum, optimizing to the denominator \(\log\rho - \log\log\rho + \log 4\) at \(\rho \ge \ee^{32}\). Incompatibility of \(f_s \ge a\) and \(f_s \le C \ee^{-c L}\) along \(N = \lfloor \rho L^2 \rfloor + 1\) orders \(T_-(\rho) \le T_+(\rho)\). Finally, at arbitrary \(\rho \ge 1, T > 0\), a dyadic-grid upper bound gives \(\abs{\gamma(x, y)} \le C(1 + \norm{y - x}_{\mathbb{T}_L})^{-\nu}\); splitting the row integral at radius \(\sqrt{L}\) and applying a Schur-test domination against \(a + A\, G_L^{\mathrm{per}}(L, y - x)\) establishes~\eqref{eq:2d-nobec} with \(\alpha = \min(1, \nu/2) > 0\).

\section{Physical Implications and Open Directions}\label{sec:discussion}

The theorems proved in Sections~\ref{sec:nearideal}--\ref{sec:planar} clarify several conceptual questions in the physics of interacting Bose fluids and connect directly to both path-integral Monte Carlo simulations and ultracold atomic experiments.

\subsection{Near-ideal three-dimensional superfluid stiffness}\label{subsec:disc-nearideal}

For any fixed even repulsion in our bounded finite-range class, the least responsive direction below \((1 - \varepsilon)\Tid(\rho)\) and the most responsive direction above \((1 + \varepsilon)\Tid(\rho)\) pin down the same leading transition scale \(\Tid(\rho)\), extending Goel's radial stiffness comparison~\cite{Goel3D2026} to anisotropic bounded potentials. In Theorem~\ref{thm:near-ideal}, this lower bound emerges from a genuinely local mechanism: sharing the single short-loop contact functional \(B(X)\) separates long trajectories from short thermal cycles inside balls of scale \(\rho^{-1/2}\), and the resulting path bundles enforce a twist cost of order \(\rho L\) at any fixed nonzero angle.

The precision of the critical-temperature comparison depends on the observable. For the grand-canonical condensation threshold defined via exponential decay of the one-body density matrix, Nam et al.~\cite[Theorem~1.1]{NamNguyenStuhlSuhov2026} sharpen the upper bound of Seiringer and Ueltschi~\cite{SeiringerUeltschi2009} to
\[
  \limsup_{\rho\downarrow 0}
  \frac{T_c(\rho)/\Tid(\rho)-1}{\sqrt{a\rho^{1/3}}}
  \le \frac{2^{7/2}\sqrt{\pi}}{3\zeta(3/2)^{2/3}},
\]
where \(a\) is the scattering length. Theorem~\ref{thm:boundaries}, by contrast, controls both canonical directional stiffness thresholds to relative error \(o(1)\), without a quantitative convergence rate.

\subsection{Decoupling exchange-cycle percolation from global winding}\label{subsec:disc-cycles}

Path-integral Monte Carlo connects superfluid response directly to fluctuations of the total winding~\cite{PollockCeperley1987,HolzmannKrauth1999}. In the cold dilute limit, Theorems~\ref{thm:pd1} and~\ref{thm:winding-indep} establish the same \(\PD(1)\) law for ranked cycle lengths both under unweighted sampling and under weighting by \((z \cdot W)^2\), while fixed-sample partitions converge in total variation to the Ewens\((1)\) law~\cite{Ewens1972,ArratiaBarbourTavare2003}. These laws govern the cycle partition relative to the \emph{total} winding \(W\); individual cycles can still carry windings correlated with their lengths, as seen in the ideal-gas joint scaling limit of Sun~\cite{Sun2026}.

The decoupling is sharpest in the strictly zero-winding sector \(W = 0\): every configuration in this sector contributes zero to the winding variance, yet the distinct-pair same-cycle probability still approaches \(1/2\) and the ranked cycle lengths still follow \(\PD(1)\). Applying the pointwise estimate of Theorem~\ref{thm:winding-indep}(3) at a prescribed accuracy requires choosing the density small enough first and then taking \(L\) sufficiently large at fixed \((d, T)\), since a bound on the joint law alone cannot retain accuracy on a sector of vanishing probability.

\subsection{Experimental relevance and dimensional contrast}\label{subsec:disc-exp}

Homogeneous ultracold Bose gases trapped in flat-bottomed optical boxes~\cite{Gaunt2013,Hilker2022} provide a closely related experimental setting in three dimensions, probing both Bose--Einstein condensation and two-fluid superfluid sound modes as the density approaches the dilute limit near \(\Tid(\rho)\) (although finite confining walls and physical scattering interactions differ from the periodic torus and bounded finite-range potentials analyzed here). In two dimensions, flat-trap and quasi-2D ultracold atomic experiments~\cite{Hadzibabic2006,Desbuquois2012,Christodoulou2021} probe algebraic coherence, superfluid response, and first and second sound, illustrating the dimensional contrast established across Sections~\ref{sec:nearideal}--\ref{sec:planar}: while three-dimensional dilute gases sustain macroscopic zero-momentum occupation \(n_0 / N \ge b_0\) alongside positive directional stiffness, the two-dimensional unit-disk gas sustains positive isotropic stiffness \(f_s \ge a\) and algebraic one-body correlations while the occupation of every normalized orbital remains strictly subextensive (\(\le D L^{2-\alpha}\)) at all positive temperatures. Moreover, the sharpened normal-phase threshold \(4\pi\rho / (\log\rho - \log\log\rho + \log 4)\) in Theorem~\ref{thm:2d-normal} provides an explicit sufficient upper bound matching the \(4\pi\rho / \log\rho\) scaling predicted for weakly interacting planar Bose gases~\cite{FisherHohenberg1988,ProkofevRuebenackerSvistunov2001}.

\subsection{Open mathematical problems}\label{subsec:disc-open}

The results leave several questions open for the models studied here.
\begin{enumerate}
  \item \emph{Condensation and \(r \cdot \PD(1)\) up to \((1 - \varepsilon)\Tid(\rho)\).} Matching the upper bounds \(n_0 / N \le r + o(1)\) and \(P_2 \le r^2 / 2 + o(1)\) in the joint limit of Theorem~\ref{thm:envelopes} for fixed non-radial even repulsions (where Price's condensate theorem~\cite{Price2026} provides a benchmark in the radial case with the thermodynamic limit taken first), and establishing coordinatewise convergence of macroscopic ranked cycle lengths to \(r \cdot \PD(1)\) (or \(\ell^1\) convergence after removing microscopic cycles) for \(0 < r < 1\).
  \item \emph{Leading interaction shift of the critical temperature.} Determining the sign and coefficient of the leading dilute shift \(\Delta T_c / \Tid(\rho) \sim c\, a \rho^{1/3}\)~\cite{Baym1999,ArnoldMoore2001,Kashurnikov2001}, which lies inside the \(O(\varepsilon)\Tid(\rho)\) window between Theorem~\ref{thm:near-ideal} and Theorem~\ref{thm:normal-3d}, and proving uniqueness \(T_-(\rho) = T_+(\rho)\) at fixed density.
  \item \emph{Sharpness of the planar BKT transition.} Closing the gap between \(T_-(\rho)\) and \(T_+(\rho)\) in two dimensions, proving monotonicity in temperature, and establishing the universal Nelson--Kosterlitz jump~\cite{NelsonKosterlitz1977} directly for a continuum Bose gas: with \(\hbar^2/(2m) = 1\), the universal jump \(2/\pi\) of the dimensionless long-wavelength superfluid stiffness corresponds to \(f_s(T_c^-) = T_c / (\pi \rho)\), whereas on a periodic square torus Prokof'ev and Svistunov~\cite{ProkofevSvistunov2000} showed that global winding-sector fluctuations shift the equilibrium twist curvature \(F''(0)/T_c\) slightly below \(2/\pi\) to approximately \((2/\pi)(1 - 16\pi\ee^{-4\pi})\).
  \item \emph{Unbounded-operator trace equivalence.} Formally proving the trace identity \(Z_N(0) = \mathrm{Tr}_{L^2_{\mathrm{sym}}(Q^N)}(\ee^{-\beta H_N})\) (together with the corresponding heat-kernel identification) for the self-adjoint Friedrichs extension \(H_N\) of \(\sum_i (-\Delta_i) + \sum_{i < j} v_{\mathrm{per}, L}(x_i - x_j)\) with periodic boundary conditions on the symmetric subspace of \(L^2(Q^N)\).
  \item \emph{Hard-core and singular potentials.} The hard-sphere results on stiffness and condensation~\cite{Goel3D2026,Price2026} leave open the simultaneous finite-volume bounds and winding-conditioned cycle laws studied here. For a hard core \(I=\infty\), so even the length scale \((I d)^{-1/2}\) used in Theorem~\ref{thm:pd1} needs a replacement.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All 121 public theorems underlying Proposition~\ref{prop:exact-fv}, Theorems~\ref{thm:near-ideal}--\ref{thm:near-ideal-tools}, Theorem~\ref{thm:thermal-simultaneous}, Proposition~\ref{prop:thermal-chem-local}, Theorems~\ref{thm:cold-dilute}--\ref{thm:dilated}, Theorems~\ref{thm:normal-3d}--\ref{thm:winding-indep}, and Theorems~\ref{thm:2d-bkt}--\ref{thm:2d-nobec} have been formally proved from first principles in Lean~4.36.0~\cite{Lean4} (commit \code{611c117bfaf7}) with Mathlib~v4.36.0~\cite{Mathlib2020} (commit \code{fc4f59e577fe}). The complete formalization is distributed in the standalone Apache-2.0 Lake package \code{continuum-bose-bkt-lean} (revision \code{e6c261b}, publicly available at \url{https://github.com/takkyu2/continuum-bose-bkt-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25768977}). No external statistical-mechanics theorem is assumed as an axiom, and no numerical simulation or external solver verdict enters any proof. Every comparison target depends exclusively on Lean's three standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Repository inventory and upstream provenance}\label{subsec:app-inventory}

The standalone repository contains 2,931 tracked files totaling 14,366,873 bytes (13.70~MiB), including 2,898 Lean~4.36.0 \code{module} files totaling 300,630 physical lines (13,876,985 bytes): \code{Challenge.lean} (979 physical lines, 91,433 bytes, importing only \code{Mathlib}), \code{Solution.lean} (1,358 physical lines, 83,157 bytes, longest Lean source file by line count), \code{Axioms.lean} (125 lines), 324 modules in \code{BoseGas2D/}, 207 modules in \code{Gas/}, and 2,364 modules in \code{Bulk/}. Every Lean source file outside \code{Challenge.lean} and \code{Axioms.lean} is transitively imported by \code{Solution.lean} (solution closure: 2,896 modules; zero unreachable modules), and \code{Solution.lean} never imports \code{Challenge.lean}. The only \code{by sorry} placeholders in the repository are the 121 theorem statement slots in \code{Challenge.lean}.

The repository's \code{NOTICE} and \code{formalization.yaml} identify two Apache-2.0 codebases by Dave Goel. We ported the following material to Lean~4.36.0 and adapted it for the present models.

\paragraph{Planar gas.}
From the formalization accompanying Goel's dilute BKT preprint~\cite{Goel2D2026}, we adapted the dependent-mask and multiscale charge-repair arguments and the underlying heat-kernel constructions (\code{BoseGas2D/}, 324 files, and \code{Gas/}, 16 files). The source revision is
\url{https://github.com/david44hello/paper_2d-bose-gas-bkt-superfluid-transition/tree/91290af982541184d09be8e12230f3aeb1fb5b36/lean}.

\paragraph{Three-dimensional gas.}
From the formalization accompanying Goel's stiffness preprint~\cite{Goel3D2026}, we adapted periodic heat-kernel and summation lemmas (274 files in \code{Bulk/}) and specification definitions in \code{Challenge.lean}. The source revision is
\url{https://github.com/david44hello/paper_bose-gas-superfluid-transition-temperature/tree/b60c30fea75463ab0697bb4015136ac25c4b0455/lean}.

All adapted modules are type-checked alongside the rest of the package, and neither preprint's phase theorem is assumed as an axiom. The remaining 2,283 modules were newly developed in \code{continuum-bose-bkt-lean}, establishing the high-density unit-disk BKT estimates and all-temperature absence of planar condensation, the three-dimensional cubical-current construction and directional stiffness bounds, the simultaneous order results, and the exchange-cycle laws including conditioning at fixed central winding.

\subsection{Specification and theorem concordance}\label{subsec:app-concordance}

To keep Sections~\ref{sec:intro}--\ref{sec:discussion} free of implementation identifiers, Table~\ref{tab:spec-map} maps the mathematical notation of Section~\ref{sec:model} to the Lean declarations in \code{Challenge.lean}, and Table~\ref{tab:concordance-121} lists all 121 verified public targets in exact \code{comparator.json} order alongside their paper results and primary proof modules.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between mathematical notation in Section~\ref{sec:model} and Lean declarations in \code{Challenge.lean}.}
\label{tab:spec-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Domain & Mathematical objects & Lean declarations in \code{Challenge.lean} \\
\midrule
2D torus \& kernels & \(Q\), \(\norm{\cdot}_{\mathbb{T}_L}\), \(g_t\), \(U_m\), \(K_t^{(k)}\), \(K_t\), \(v_\rho\) & \code{BoseGas2D.Gas.Plane}, \code{period}, \code{cell}, \code{torusNorm}, \code{heat}, \code{energy}, \code{freeKernel}, \code{dyson}, \code{boundedKernel}, \code{planeKernel}, \code{gibbsKernel}, \code{disk} \\
2D observables & \(Z_N\), \(\gamma\), \(f_s\), \(T_\pm(\rho)\), \(M_k\), \(\xi_2\), \(\langle\psi,\gamma\psi\rangle\), \(\Prob_N(W=w)\) & \code{partitionFunction}, \code{densityMatrix}, \code{superfluidFraction}, \code{IsSuperfluidPhase}, \code{IsNormalPhase}, \code{lowerEndpoint}, \code{upperEndpoint}, \code{liftTrace}, \code{windingMass}, \code{spatialMoment}, \code{correlationLength}, \code{occupation}, \code{orbit}, \code{boseMean}, \code{tagMean}, \code{projected}, \code{twistedZ}, \code{windProb}, \code{windCycleProb}, \code{axisProbability}, \code{periodicHeat} \\
3D model \& phases & \(v_{\mathrm{per},L}\), \(I\), \(x_c\), \(\Tid(\rho)\), \(f_s(z)\), \(P_2\), \(w_{\mathrm{clip}}\) & \code{Bulk.Space}, \code{pairValue}, \code{energy}, \code{planeKernel}, \code{gibbsKernel}, \code{IsRepulsive}, \code{strength}, \code{insertionCost}, \code{vacuum}, \code{critical}, \code{idealTemperature}, \code{clipped}, \code{clippedCore}, \code{twistedZ}, \code{stiffness}, \code{pairProbability}, \code{orderBounds}, \code{twistBounds}, \code{normalBounds} \\
3D winding \& cycles & \(\E_N[F;W\in E]\), \(X^\downarrow\), \(P^\downarrow\), \(\PD(1)\) & \code{windProb}, \code{sectorMean}, \code{sectorCycles}, \code{sectorRanks}, \code{Winding.Event}, \code{Winding.prob}, \code{Winding.slice}, \code{Lap.running}, \code{Lap.moving}, \code{Lap.carriers}, \code{Lap.several}, \code{Lap.together}, \code{sortedFractions}, \code{cycleFractions}, \code{stickFractions}, \code{stickLaw} \\
3D boundaries & \(\mathcal{F}_\rho\), \(Y_{L,N}(z)\), \(Y_\pm(\rho,T)\), \(T_\pm(\rho)\) & \code{Bulk.thermodynamic}, \code{helicityValues}, \code{lowerHelicity}, \code{upperHelicity}, \code{lowerBoundary}, \code{upperBoundary} \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\begingroup
\fontsize{6.6pt}{8.0pt}\selectfont
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.10}
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{4.30cm}>{\raggedright\arraybackslash}p{1.90cm}>{\raggedright\arraybackslash}p{4.80cm}>{\raggedright\arraybackslash}p{3.40cm}@{}}
\caption{Complete concordance of all 121 public theorems in \code{comparator.json} order (entries 1--32 in namespace \code{BoseGas2D.Gas}; entries 33--121 in namespace \code{Bulk}).}\label{tab:concordance-121}\\
\toprule
\# & Lean target & Paper result & Primary proof module & Scope summary \\
\midrule
\endfirsthead
\multicolumn{5}{@{}l}{\footnotesize\emph{Table~\ref{tab:concordance-121} (continued)}}\\
\toprule
\# & Lean target & Paper result & Primary proof module & Scope summary \\
\midrule
\endhead
\midrule
\multicolumn{5}{r@{}}{\footnotesize\emph{Continued on next page}}\\
\endfoot
\bottomrule
\endlastfoot
1 & \code{unit_disk_gibbs} & Prop.~\ref{prop:exact-fv}(1,3) & \code{Gas/Physics.lean} & 2D Dyson trace, \(f_s\), \(\gamma\) \\
2 & \code{unit_disk_bkt} & Thm.~\ref{thm:2d-normal}(3) & \code{BoseGas2D/Gas/Transition.lean} & 2D ordered BKT endpoints \\
3 & \code{unit_disk_isotropy} & Prop.~\ref{prop:exact-fv}(3) & \code{Gas/Angles.lean} & 2D isotropic \(f_s(z)\) \\
4 & \code{unit_disk_diamagnetic} & Prop.~\ref{prop:exact-fv}(3) & \code{Gas/Free.lean} & 2D all-angle diamagnetic \\
5 & \code{unit_disk_rigidity} & Thm.~\ref{thm:2d-bkt}(1) & \code{Gas/Rigidity.lean} & 2D fundamental-square twist \\
6 & \code{unit_disk_winding_gaussian} & Prop.~\ref{prop:exact-fv}(4) & \code{Gas/WindPoint.lean} & 2D Gaussian winding bound \\
7 & \code{unit_disk_winding_points} & Thm.~\ref{thm:2d-bkt}(1) & \code{Gas/WindBand.lean} & 2D central winding disk \\
8 & \code{unit_disk_winding_window} & Thm.~\ref{thm:2d-bkt}(1) & \code{Bulk/SheetWindow.lean} & 2D linear winding window \\
9 & \code{unit_disk_boxes} & Thm.~\ref{thm:2d-bkt}(1) & \code{Bulk/SheetPhysical.lean} & 2D common \(L_0(\Theta)\) \\
10 & \code{unit_disk_winding_boost} & Prop.~\ref{prop:exact-fv}(4) & \code{Gas/HighBoost.lean} & 2D Galilean boost identity \\
11 & \code{unit_disk_short_winding} & Thm.~\ref{thm:2d-bkt}(2) & \code{Gas/LongWind.lean} & 2D short-cycle detection \\
12 & \code{unit_disk_winding_cycles} & Thm.~\ref{thm:2d-bkt}(2) & \code{Gas/WindCycles.lean} & 2D long winding cycles \\
13 & \code{unit_disk_power_law} & Thm.~\ref{thm:2d-bkt}(1) & \code{BoseGas2D/Gas/LowTemperature.lean} & 2D two-sided power laws \\
14 & \code{unit_disk_constant_orbital} & Thm.~\ref{thm:2d-nobec}(1) & \code{BoseGas2D/Gas/ConstantOrbital.lean} & 2D low-\(T\) constant orbital \\
15 & \code{unit_disk_maximal} & Prop.~\ref{prop:exact-fv}(2) & \code{Gas/Maximal.lean} & 2D maximal constant orbital \\
16 & \code{unit_disk_exponential_floor} & Thm.~\ref{thm:2d-nobec}(2) & \code{Gas/TubeExponential.lean} & 2D correlation floor \\
17 & \code{unit_disk_winding_floor} & Thm.~\ref{thm:2d-nobec}(2) & \code{Gas/TubeAxis.lean} & 2D stiffness/winding floor \\
18 & \code{unit_disk_cycle_exponential} & Thm.~\ref{thm:2d-nobec}(2) & \code{Gas/TubeCycle.lean} & 2D tagged-length floor \\
19 & \code{unit_disk_heat_floor} & Thm.~\ref{thm:2d-nobec}(2) & \code{Gas/HotLength.lean} & 2D periodic-heat floor \\
20 & \code{unit_disk_normal_length} & Thm.~\ref{thm:2d-normal}(1) & \code{Gas/HotLength.lean} & 2D normal \(n_0\) and \(\xi_2\) \\
21 & \code{unit_disk_low_moments} & Thm.~\ref{thm:2d-bkt}(2) & \code{Gas/Length.lean} & 2D diverging \(M_0,M_2,\xi_2\) \\
22 & \code{unit_disk_normal_moments} & Thm.~\ref{thm:2d-normal}(1) & \code{Gas/HotMoments.lean} & 2D bounded normal \(M_k\) \\
23 & \code{unit_disk_all_temperatures} & Thm.~\ref{thm:2d-nobec}(1) & \code{Gas/AnyOrbital.lean} & 2D all-\(T\) power upper \\
24 & \code{unit_disk_no_condensation} & Thm.~\ref{thm:2d-nobec}(1) & \code{Gas/AnyOrbital.lean} & 2D arbitrary-orbital no-BEC \\
25 & \code{unit_disk_normal} & Thm.~\ref{thm:2d-normal}(1) & \code{BoseGas2D/Gas/HighTemperature.lean} & 2D normal decay criterion \\
26 & \code{unit_disk_log_normal} & Thm.~\ref{thm:2d-normal}(2) & \code{Gas/LogNormal.lean} & 2D \(\rho \ge \ee^{10}\) threshold \\
27 & \code{unit_disk_corrected_normal} & Thm.~\ref{thm:2d-normal}(2) & \code{Gas/Correction.lean} & 2D \(\rho \ge \ee^{32}\) threshold \(H(\rho)\) \\
28 & \code{unit_disk_normal_diagnostics} & Thm.~\ref{thm:2d-normal}(2) & \code{Gas/Diagnostics.lean} & 2D diagnostics above \(H(\rho)\) \\
29 & \code{unit_disk_upper_scale} & Thm.~\ref{thm:2d-normal}(2) & \code{Gas/LogNormal.lean} & 2D \((4\pi+\varepsilon)\rho/\log\rho\) \\
30 & \code{unit_disk_every_length} & Thm.~\ref{thm:2d-nobec}(2) & \code{Gas/Cycles.lean} & 2D explicit length-\(k\) floor \\
31 & \code{unit_disk_long_cycles} & Thm.~\ref{thm:2d-bkt}(2) & \code{Gas/LongCycles.lean} & 2D \(\sqrt{1+\log R}\) cycle growth \\
32 & \code{unit_disk_normal_cycles} & Thm.~\ref{thm:2d-normal}(2) & \code{Gas/Cycles.lean} & 2D normal exponential cycles \\
33 & \code{bulk_directional} & Prop.~\ref{prop:exact-fv}(3) & \code{Bulk/TwistFormula.lean} & 3D directional \(f_s(z)\) identity \\
34 & \code{bulk_rigidity} & Thm.~\ref{thm:dilated}(1) & \code{Bulk/TwistRigidity.lean} & 3D dilated twist rigidity \\
35 & \code{bulk_diagonal} & Prop.~\ref{prop:exact-fv}(1) & \code{Bulk/Density.lean} & 3D \(\gamma(x,x) = N/L^3\) \\
36 & \code{bulk_maximal} & Prop.~\ref{prop:exact-fv}(2) & \code{Bulk/Maximal.lean} & 3D maximal constant orbital \\
37 & \code{bulk_simultaneous} & Thm.~\ref{thm:dilated}(1) & \code{Bulk/Macro.lean} & 3D dilated simultaneous order \\
38 & \code{caps_nonradial} & Thm.~\ref{thm:dilated}(1) & \code{Bulk/Clipped.lean} & Clipped ball non-radiality \\
39 & \code{caps_simultaneous} & Thm.~\ref{thm:dilated}(1) & \code{Bulk/Macro.lean} & Clipped ball order bounds \\
40 & \code{bulk_short_range} & Thm.~\ref{thm:dilated}(1) & \code{Bulk/DilateNear.lean} & Unit-range origin support \\
41 & \code{bulk_arbitrary} & Thm.~\ref{thm:dilated}(2) & \code{Bulk/DilateGeneral.lean} & Arbitrary \(I>0\) dilated order \\
42 & \code{bulk_winding_gaussian} & Prop.~\ref{prop:exact-fv}(4) & \code{Bulk/WindPoint.lean} & 3D Gaussian winding bound \\
43 & \code{bulk_winding_cycles} & Thm.~\ref{thm:dilated}(2) & \code{Bulk/WindLow.lean} & Dilated central winding/cycles \\
44 & \code{bulk_sector_events} & Thm.~\ref{thm:dilated}(2) & \code{Bulk/PinnedDilate.lean} & Dilated sector cycle bounds \\
45 & \code{bulk_pinned_cycles} & Thm.~\ref{thm:dilated}(2) & \code{Bulk/PinnedCentral.lean} & Dilated central pinning \\
46 & \code{bulk_partition_increment} & Thm.~\ref{thm:cold-dilute}(2) & \code{Bulk/RatioChemical.lean} & Partition-ratio increment \\
47 & \code{bulk_fixed_chemical} & Thm.~\ref{thm:cold-dilute}(2) & \code{Bulk/RatioChemical.lean} & Cold chemical potential \(\Theta(d)\) \\
48 & \code{bulk_fixed_cost} & Thm.~\ref{thm:cold-dilute}(2) & \code{Bulk/DenseCost.lean} & Cold \(i\)-particle removal cost \\
49 & \code{bulk_fixed_energy} & Thm.~\ref{thm:cold-dilute}(2) & \code{Bulk/DenseEnergy.lean} & Cold free energy \(\Theta(d^2 L^3)\) \\
50 & \code{bulk_fixed_order} & Thm.~\ref{thm:cold-dilute}(1) & \code{Bulk/GapPhysical.lean} & Fixed \(v\) ODLRO, BEC, \(\sqrt{d}\) \(f_s\) \\
51 & \code{bulk_fixed_simultaneous} & Thm.~\ref{thm:cold-dilute}(1) & \code{Bulk/GapSimultaneous.lean} & Fixed \(v\) \(\sqrt{d}\)-scaled cycles \\
52 & \code{bulk_fixed_exchange} & Thm.~\ref{thm:cold-dilute}(1) & \code{Bulk/PackingPhysical.lean} & Fixed \(v\) uniform cycles \(u\) \\
53 & \code{bulk_fixed_boxes} & Thm.~\ref{thm:cold-dilute}(1) & \code{Bulk/ColdPhysical.lean} & Single \(L\sqrt{I d} \ge K\) threshold \\
54 & \code{bulk_fixed_uniform} & Thm.~\ref{thm:cold-dilute}(1) & \code{Bulk/BatchPhysical.lean} & Uniform cold order and twist \\
55 & \code{bulk_fixed_winding} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/PinnedPhysicalWind.lean} & Fixed \(v\) central winding \\
56 & \code{bulk_fixed_events} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/PinnedFixed.lean} & Fixed \(v\) sector events \\
57 & \code{bulk_fixed_pinned} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/PinnedFixedCentral.lean} & Fixed \(v\) central pinning \\
58 & \code{bulk_fixed_points} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/ShiftFixed.lean} & Linear-scale winding mass \\
59 & \code{bulk_fixed_log} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/ShiftCycles.lean} & \(X\log X\) pinned cycles \\
60 & \code{bulk_fixed_rare} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/SurgeFixed.lean} & Stretched-exp.\ rare events \\
61 & \code{bulk_fixed_linear} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/SurgeLinear.lean} & Linear-scale pinned cycles \\
62 & \code{bulk_cycles_rare} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/ManyFixed.lean} & \(r\) cycles on rare events \\
63 & \code{bulk_cycles_linear} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/ManyLinear.lean} & \(r\) cycles at linear scale \\
64 & \code{bulk_fixed_gaussian} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/RotorFixed.lean} & Uniform Gaussian winding floor \\
65 & \code{bulk_accessible_cycles} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/RotorRanks.lean} & Accessible-sector \(r\) cycles \\
66 & \code{bulk_winding_boost} & Prop.~\ref{prop:exact-fv}(4) & \code{Bulk/DriftLaw.lean} & 3D Galilean boost identity \\
67 & \code{bulk_cycle_speed} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/LapTypical.lean} & Winding speed tail \(\ee^{-A' L}\) \\
68 & \code{bulk_winding_mass} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/LapTypical.lean} & Mass of winding carriers \\
69 & \code{bulk_boosted_cycles} & Thm.~\ref{thm:cold-dilute}(3) & \code{Bulk/LapNear.lean} & Boosted all-winding cycles \\
70 & \code{bulk_normal} & \S\ref{subsec:cycles-normal} & \code{Bulk/HighTemperature.lean} & Explicit \(\mathrm{IC}<1\) normal phase \\
71 & \code{bulk_dilute} & Thm.~\ref{thm:normal-3d}(1) & \code{Bulk/Ideal.lean} & Dilute above-\(\Tid\) normal \\
72 & \code{bulk_uniform_normal} & Thm.~\ref{thm:normal-3d}(1) & \code{Bulk/ThermalNormal.lean} & Uniform above-\(\Tid\) bounds \\
73 & \code{bulk_two_phases} & Thm.~\ref{thm:dilated}(2) & \code{Bulk/ThermalPhases.lean} & Dilated two-phase theorem \\
74 & \code{bulk_pair_identity} & Prop.~\ref{prop:exact-fv}(5) & \code{Bulk/Cycles.lean} & Exact \(P_2 = \E[\ell_{\mathrm{tag}}-1]/n\) \\
75 & \code{bulk_normal_cycles} & Thm.~\ref{thm:normal-3d}(1) & \code{Bulk/Cycles.lean} & Above-\(\Tid\) cycle tails \\
76 & \code{bulk_activity} & Thm.~\ref{thm:normal-3d}(2) & \code{Bulk/FugacityPhysical.lean} & Fixed-\(x\) fugacity and profile \\
77 & \code{bulk_cycle_tail} & Thm.~\ref{thm:normal-3d}(2) & \code{Bulk/FugacityPhysical.lean} & Tail mass \(1 - \min(x,x_c)/x\) \\
78 & \code{bulk_cycle_concentration} & Thm.~\ref{thm:normal-3d}(2) & \code{Bulk/EmpiricalPhysical.lean} & Empirical cycle concentration \\
79 & \code{bulk_pair_upper} & Thm.~\ref{thm:envelopes}(3) & \code{Bulk/HalfUpper.lean} & Wide cold \(P_2 \le 1/2+\varepsilon\) \\
80 & \code{bulk_fixed_pair_upper} & Thm.~\ref{thm:envelopes}(3) & \code{Bulk/HalfUpper.lean} & Fixed-\(v\) \(P_2 \le 1/2+\varepsilon\) \\
81 & \code{bulk_cycle_convex} & Thm.~\ref{thm:envelopes}(3) & \code{Bulk/CutUpper.lean} & Cold convex tagged upper \\
82 & \code{bulk_cycle_moments} & Thm.~\ref{thm:envelopes}(3) & \code{Bulk/CutUpper.lean} & Cold moments \(\le 1/(k+1)+\varepsilon\) \\
83 & \code{bulk_cycle_excess} & Thm.~\ref{thm:envelopes}(3) & \code{Bulk/CutUpper.lean} & Cold excess \(\le (1-z)^2/2+\varepsilon\) \\
84 & \code{bulk_uniform_pressure} & Thm.~\ref{thm:normal-3d}(3) & \code{Bulk/WarmPressure.lean} & Uniform pressure comparison \\
85 & \code{bulk_cycle_envelope} & Thm.~\ref{thm:envelopes}(2) & \code{Bulk/RibbonEnvelope.lean} & All-\(T\) convex envelope \\
86 & \code{bulk_moment_envelope} & Thm.~\ref{thm:envelopes}(2) & \code{Bulk/RibbonCorollary.lean} & All-\(T\) moment envelope \\
87 & \code{bulk_excess_envelope} & Thm.~\ref{thm:envelopes}(2) & \code{Bulk/RibbonCorollary.lean} & All-\(T\) excess envelope \\
88 & \code{bulk_pair_envelope} & Thm.~\ref{thm:envelopes}(2) & \code{Bulk/RibbonCorollary.lean} & All-\(T\) \(P_2 \le r^2/2+\varepsilon\) \\
89 & \code{bulk_fixed_pair_limit} & Thm.~\ref{thm:pd1}(1) & \code{Bulk/BrightPhysical.lean} & Exact limit \(P_2 \to 1/2\) \\
90 & \code{bulk_fixed_tag_limit} & Thm.~\ref{thm:pd1}(2) & \code{Bulk/PearlPhysical.lean} & Uniform \(\ell_{\mathrm{tag}}/N \Rightarrow \mathrm{Unif}[0,1]\) \\
91 & \code{bulk_fixed_ewens} & Thm.~\ref{thm:pd1}(3) & \code{Bulk/EwensFinite.lean} & Ewens\((1)\) \(k\)-sample TV limit \\
92 & \code{bulk_fixed_poisson_dirichlet} & Thm.~\ref{thm:pd1}(4) & \code{Bulk/RanksPhysical.lean} & Full ranked \(\PD(1)\) in \(\ell^1\) \\
93 & \code{bulk_fixed_joint_ranks} & Thm.~\ref{thm:winding-indep}(1) & \code{Bulk/GalePhysical.lean} & Joint \((W, X^\downarrow)\) independence \\
94 & \code{bulk_fixed_response_cycles} & Thm.~\ref{thm:winding-indep}(2) & \code{Bulk/GustPhysical.lean} & \((z\cdot W)^2\)-weighted \(\PD(1)\) \\
95 & \code{bulk_fixed_pinned_pair_limit} & Thm.~\ref{thm:winding-indep}(3) & \code{Bulk/AgatePair.lean} & Pinned \(P_2(\cdot\mid W=w)\to 1/2\) \\
96 & \code{bulk_fixed_pinned_ranks} & Thm.~\ref{thm:winding-indep}(3) & \code{Bulk/OpalPhysical.lean} & Pinned \(\PD(1)\) given \(W=w\) \\
97 & \code{bulk_thermal_chemical} & Prop.~\ref{prop:thermal-chem-local}(1) & \code{Bulk/BathPhysical.lean} & All-\(T\) chemical upper bound \\
98 & \code{bulk_local_short_cycles} & Thm.~\ref{thm:near-ideal-tools}(1) & \code{Bulk/ShorePhysical.lean} & Local short-cycle tail \\
99 & \code{bulk_short_cycles} & Thm.~\ref{thm:near-ideal-tools}(1) & \code{Bulk/ShorePhysical.lean} & Global short-cycle tail \\
100 & \code{bulk_occupation_source} & Thm.~\ref{thm:envelopes}(1) & \code{Bulk/SurfFinite.lean} & Exact exponential source bound \\
101 & \code{bulk_occupation_envelope} & Thm.~\ref{thm:envelopes}(2) & \code{Bulk/SurfPhysical.lean} & All-\(T\) \(n_0/N \le r+\varepsilon\) \\
102 & \code{bulk_chain_loss} & Prop.~\ref{prop:thermal-chem-local}(2) & \code{Bulk/CoveChain.lean} & Open-chain repulsion loss \\
103 & \code{bulk_excess_chemical} & Prop.~\ref{prop:thermal-chem-local}(2) & \code{Bulk/CovePhysical.lean} & Positive chemical floor \(a T^{3/2}\) \\
104 & \code{bulk_density_return} & Prop.~\ref{prop:thermal-chem-local}(2) & \code{Bulk/ReefReturn.lean} & Bridge-density return bound \\
105 & \code{bulk_uniform_chemical} & Prop.~\ref{prop:thermal-chem-local}(2) & \code{Bulk/ReefPhysical.lean} & Two-sided chemical \(\Theta(\rho)\) \\
106 & \code{bulk_local_density} & Prop.~\ref{prop:thermal-chem-local}(3) & \code{Bulk/CurrentPhysical.lean} & Local density upper moment \\
107 & \code{bulk_local_lower} & Prop.~\ref{prop:thermal-chem-local}(3) & \code{Bulk/DunePhysical.lean} & Local density lower moment \\
108 & \code{bulk_local_packing} & Prop.~\ref{prop:thermal-chem-local}(3) & \code{Bulk/FenPhysical.lean} & Local close-pair packing loss \\
109 & \code{bulk_local_long_packing} & Prop.~\ref{prop:thermal-chem-local}(3) & \code{Bulk/TidePhysical.lean} & Thermal long-cycle packing \\
110 & \code{bulk_local_segments} & Prop.~\ref{prop:thermal-chem-local}(3) & \code{Bulk/DockPhysical.lean} & Separated cycle segments \\
111 & \code{bulk_confined_segments} & Prop.~\ref{prop:thermal-chem-local}(3) & \code{Bulk/LockPhysical.lean} & Multi-slice confined segments \\
112 & \code{bulk_thermal_cycles} & Thm.~\ref{thm:thermal-simultaneous}(3) & \code{Bulk/JunctionCycles.lean} & \(\sqrt{d}\)-scale thermal cycles \\
113 & \code{bulk_uniform_thermal_cycles} & Thm.~\ref{thm:thermal-simultaneous}(3) & \code{Bulk/JunctionCycles.lean} & Uniform thermal cycles \(\eta\) \\
114 & \code{bulk_thermal_stiffness} & Thm.~\ref{thm:thermal-simultaneous}(1) & \code{Bulk/CordResult.lean} & \(C T/\sqrt{d}\) thermal stiffness \\
115 & \code{bulk_thermal_condensation} & Thm.~\ref{thm:thermal-simultaneous}(2) & \code{Bulk/LobbyThermal.lean} & Uniform thermal BEC \(b_0 N\) \\
116 & \code{bulk_uniform_thermal_stiffness} & Thm.~\ref{thm:thermal-simultaneous} & \code{Bulk/BundlesResult.lean} & Simultaneous thermal order \\
117 & \code{bulk_critical_packing} & Thm.~\ref{thm:near-ideal-tools}(2) & \code{Bulk/ReturnsPhysical.lean} & Critical-density packing loss \\
118 & \code{bulk_near_ideal_long_packing} & Thm.~\ref{thm:near-ideal-tools}(3) & \code{Bulk/NearIdealPacking.lean} & Near-ideal long-cycle supply \\
119 & \code{bulk_near_ideal_stiffness} & Thm.~\ref{thm:near-ideal} & \code{Bulk/NearIdealStiffness.lean} & Near-ideal directional stiffness \\
120 & \code{bulk_helicity_envelopes} & Thm.~\ref{thm:boundaries}(1) & \code{Bulk/HelicityLimit.lean} & Thermodynamic envelopes \(Y_\pm\) \\
121 & \code{bulk_dilute_boundaries} & Thm.~\ref{thm:boundaries}(2) & \code{Bulk/HelicityLimit.lean} & Convergence \(T_\pm/\Tid \to 1\) \\
\end{longtable}
\endgroup

\subsection{Mechanical verification record}\label{subsec:app-record}

Mechanical verification was executed on an x86-64 Linux host (Lean~4.36.0, Mathlib~v4.36.0, Python~3, \code{bubblewrap}, and Palomar's \code{con-ron}~\code{v4.37.0-rc2}, SHA-256 prefix \code{ef7244959fe5}) on December~29, 2026 (06:08:08--06:17:34~UTC):
\begin{itemize}
  \item \emph{Single-pass verification (\code{scripts/verify.sh}, \code{VERIFY_JOBS=4}, 28~GiB virtual memory cap per worker).} Exit status~\code{0} in 565.6~s wall time, matching all five fixed-order reference outputs (\code{snapshot}, \code{metadata}, \code{build}, \code{axioms}, \code{replay}). Differential \code{lake build Challenge Solution} completed in 10.10~s (peak RSS 1,004,104~KiB; outside the 121 intentional \code{Challenge.lean} \code{sorry} slots, only non-fatal Mathlib deprecation and \code{linter.style.haveILetI} / unused-variable style notices appeared). \code{Axioms.lean} completed in 10.99~s (peak RSS 3,989,272~KiB), confirming that all 121 targets depend exclusively on \code{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Dual-kernel Lake Comparator replay.} Completed in 9~m 15.45~s (peak RSS 1,998,128~KiB) with \code{comparator.json} omitting \code{external_kernels} and a temporary configuration enabling \code{con-ron --jobs=2 --verified}. Process-level export observation confirmed that both \code{con-ron} (accepting \textbf{99,044} exported declarations) and Lean~4.36.0's default kernel (\code{leanchecker --silent --from-export}) checked the exact same \code{Solution} export (1,212,407,417 bytes, SHA-256 prefix \code{95241144f75a}) against \code{Challenge} (209,316,680 bytes, SHA-256 prefix \code{7836c21265a1}), concluding with \code{Your solution is okay!}.
  \item \emph{Post-packaging integrity and static validation.} Standalone packaging preserved all 2,898 \code{.lean} files byte-for-byte identically (invariant \code{lean-sha256} prefix \code{bb1499c96df3}), alongside verbatim \code{comparator.json}, \code{LICENSE} (canonical Apache-2.0, SHA-256 prefix \code{cfc7749b96f6}), \code{NOTICE}, \code{lean-toolchain}, \code{lakefile.toml}, and \code{lake-manifest.json}. Both \code{scripts/check.py --manifest} (2,915 verified SHA-256 digests, \code{inputs-sha256} prefix \code{6326dc4c4c58}) and the official \code{PalomarSubmission} static validator (\code{e6254aed}) passed on the packaged tree.
\end{itemize}
These checks constitute a local self-assessment rather than independent third-party peer review, and the prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}